\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array,booktabs,longtable}
\usepackage{microtype}
\usepackage[unicode,hidelinks,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Unconditional Direct Analytic Subconvexity for Equal-Rank Rankin--Selberg L-Functions of GL\_n x GL\_n},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={The archimedean t-aspect and the depth aspect at a fixed prime},
  bookmarksnumbered=true
}
\theoremstyle{plain}
\newtheorem*{maintheorem}{Theorem}
\title{Unconditional Direct Analytic Subconvexity for\\
Equal-Rank Rankin--Selberg $L$-Functions of $\mathrm{GL}_n \times \mathrm{GL}_n$}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-01}

\begin{document}
\maketitle

\begin{abstract}
Let $\Pi_1,\Pi_2$ be fixed unitary cuspidal automorphic representations of
$\mathrm{GL}_n(\mathbb A_{\mathbb Q})$, $n\ge2$. For the finite part of
their Rankin--Selberg $L$-function we prove the unconditional bounds
\[
\begin{aligned}
 |L_f(1/2+it,\Pi_1\times\Pi_2)|
    &\ll_{\Pi_1,\Pi_2} (1+|t|)^{n^2/4-\delta_n},\\
 |L_f(1/2,(\Pi_1\otimes\chi)\times\Pi_2)|
    &\ll_{\Pi_1,\Pi_2,p} Q^{n^2/4-\delta_{n,p}},
\end{aligned}
\]
where $\delta_n=(512\,n\,4^n)^{-1}$ and $\delta_{n,p}=(512\,n^2\,4^n)^{-1}$.
Here $t$ is real and $\chi$ is a primitive Dirichlet character of
conductor $Q=p^k$ at a fixed prime $p$. We allow both parities of
$k\ge1$, including at $2$ and at primes where either input ramifies.
We average the squared modulus of a mirabolic Eisenstein series over
the unipotent centralizer of a regular nilpotent. Cancellation on
lattice segments comes from a derivative of order $2n+1$ at infinity
and a polynomial phase of degree $2n+1$ at $p$.
\end{abstract}

\section{The bounds and the method}\label{sec:1}

\begin{maintheorem}
Fix an integer $n\ge2$ and two unitary cuspidal automorphic
representations $\Pi_1,\Pi_2$ of $\mathrm{GL}_n(\mathbb A_{\mathbb Q})$.
Write $L_f$ for the product over the finite places, continued from the right.
One may take
\[
\delta_n=\frac{1}{512\,n\,4^n},\qquad
 \delta_{n,p}=\frac{1}{512\,n^2\,4^n}.
\]
Then for $t\in\mathbb R$,
\begin{equation}
|L_f(1/2+it,\Pi_1\times\Pi_2)|
 \ll_{\Pi_1,\Pi_2} (1+|t|)^{n^2/4-\delta_n}.
\tag{1}\label{eq:1}
\end{equation}
For any fixed prime $p$ and any Dirichlet character of conductor
$Q=p^k$, $k\ge 1$, using its associated primitive idele class character $\chi$,
\begin{equation}
|L_f(1/2,(\Pi_1\otimes\chi)\times\Pi_2)|
 \ll_{\Pi_1,\Pi_2,p} Q^{n^2/4-\delta_{n,p}}.
\tag{2}\label{eq:2}
\end{equation}
This includes even and odd $k$, $p=2$, and ramification of either fixed input at $p$.
For the completion $\Lambda(s)=L_\infty(s)L_f(s)$ the same bounds hold
for the values of the meromorphic product $\Lambda(s)(1/L_\infty)(s)$
at the indicated points. If the completion includes a factor
$\mathfrak f^{s/2}$, also multiply by $\mathfrak f^{-s/2}$.
The reciprocal gamma product is entire. At a pole of a gamma factor
one takes the value after analytic continuation of the product.
\end{maintheorem}

The two estimates concern separate aspects. In \eqref{eq:1} the height
on the critical line varies. In \eqref{eq:2} we stay at the center and
vary the twist at one fixed prime. The proof requires no self-duality, local
temperedness or bounds towards Ramanujan. It is independent of GRH
and global tensor-product functoriality.

At a good finite prime $\ell$, with Satake parameters $\alpha_i,\beta_j$, the inverse
Euler polynomial in $X=\ell^{-s}$ is
\begin{equation}
\prod_{i,j=1}^n(1-\alpha_i\beta_j\chi_\ell(\ell)X).
\tag{3}\label{eq:3}
\end{equation}
At trivial twist the coefficient of $X^2$ in its reciprocal is
$h_2(\alpha)h_2(\beta)+e_2(\alpha)e_2(\beta)$, where $h_2$ and $e_2$
are the complete and elementary symmetric functions. Multiplying the
standard coefficients term by term would lose the second summand.

There are $n^2$ real gamma shifts, splitting each complex gamma factor
into two. At $p$ the fixed tensor of local Weil--Deligne parameters has
dimension $n^2$ and bounded ramification breaks. For large $k$ the
character has upper break $k-1$ above them all. On that group the
fixed Weil action is trivial and the twisted action a nontrivial scalar
character. The invariants there and on all earlier groups, including
inertia, vanish. Above the break the action is trivial. Thus $L_p=1$
and the Artin conductor exponent is $n^2 k$, with zero monodromy
correction. Elsewhere finite unramified twists preserve the conductor.
The real parameters of a Dirichlet twist have just two possible
parities. Thus the analytic conductors are comparable to
$(1+|t|)^{n^2}$ and $Q^{n^2}$ respectively. This explains the common convexity exponent.

\subsection{Where the saving enters}

Throughout set $r=n-1$, $N=n(n-1)/2$, $d=2n+1$, $J_0=4^n$.
Write $q=\sqrt{|t|}$ for large $|t|$ and $q=p^m$ for
$k=2m+\iota$, $\iota\in\{0,1\}$. At the varying place our local
integral has size $q^{-r/2-N}=q^{-(n^2-1)/2}$. To beat convexity
we must therefore save a power over $q^{1/2}$ in the global period.
After Cauchy--Schwarz this amounts to saving a power over $q$ in
a mean square of the Eisenstein series. Already on the identity
lattice the positive majorant in Appendix~\ref{app:scope} has mean
square comparable to $q$. On a shell of radius comparable to $q$
the radial weight has size $q^{-1/2}$, and on average the moving
direction admits about $q$ rows.

\paragraph{Moving the direction.}
We average over the $r$-dimensional unipotent centralizer of a regular
nilpotent. This moves the second cusp form along with the Eisenstein
series. At infinity a derivative in a centralizer direction contains
a last-row operator. Its linear term cancels the contribution from
the upper left block. Weighted Poincar\'e--Birkhoff--Witt (PBW)
elimination gives the derivative bounds \eqref{eq:17} and hence the
integrated supremum estimate \eqref{eq:29}. At $p$ we choose a
centralizer eigenvector, giving \eqref{eq:51}. At odd depth the
support bound and the commutator pairing \eqref{eq:50a} give matching
upper and lower bounds $p^N$ for the dimension of each character
space. Having chosen the second vector, we can prescribe the first
restriction to be the conjugate of the second.

\paragraph{Cancellation on segments.}
A positive period controls the short vectors of the lattice and its
dual. The count in \S\ref{sec:4} leaves the case of long rows with
controlled minima. At infinity, when $R\asymp q$, a typical short
direction has longitudinal component of size $q^{1-1/n}$. This
leaves a segment of length about $q^{1/n}$. The logarithmic phase
has derivative of order $j$ on the scale $q^{2-j/n}$. At $j=2n$
this is still of order one. At $j=d$ it is of order $q^{-1/n}$,
and the rational term is smaller on the cone. After $d-2$ differences
we can use the second derivative test.

At $p$ a moving line modulo $q$ takes the place of the cone.
The step of the progressions in \S\ref{sec:13} makes the logarithmic
phase polynomial of degree $d$ modulo $Q$, at the cost of shortening
the progressions. These effects cancel in $D_d X^{-d}$, where $D_d$
is the reduced denominator of the leading coefficient and $X$ bounds
the progression length. At $R\asymp q$ we recover the scale
$O_{n,p}(q^{-1/n})$. Now $d-1$ differences leave a linear phase.
The resulting mean squares \eqref{eq:47} and \eqref{eq:66} combine
with the same height estimate \eqref{eq:12}.

Here are the parameters used in the estimates. Use $a=a_\infty$
in \S\S\ref{sec:7}--\ref{sec:10} and $a=a_p$ in \S\S\ref{sec:12}--\ref{sec:14}, where
\[
a_\infty=\frac1{32 n J_0},\qquad a_p=\frac{a_\infty}{n},
 \qquad \tau_*=\frac1{8nd},\qquad \Delta=q^{a/(8n)} .
\]
In particular $J_0\ge4n^2\ge nd$ by induction starting at $n=2$
and using $(n+1)^2\le4n^2$. Hence
$(3n+2)a\le\tau_*$ and $da\le 1/(32n)$.
We reserve $a$ in these estimates for the small exponent and
use $\mathbf a$ for a diagonal matrix.

\subsection{Related work}

For general pairs Soundararajan and Thorner
\cite[Corollary~2.7 in the preprint]{ST} obtain a logarithmic
saving with a factor $|L(3/2,\Pi_1\times\Pi_2)|^2$.
In rank two Michel and Venkatesh \cite[Theorem~1.2]{MV} prove
subconvexity with the second representation fixed. Sun
\cite[Theorem~1]{Sun} treats full-level forms and twists of depth
$k\ge12$. With the second input fixed, Humphries and Yang
\cite[Theorem~A]{HY} give the exponent $1/2-1/64+\epsilon$ in the
analytic conductor of the first input. In rank two this conductor
grows quadratically in each of our two parameters.

\paragraph{Equal-rank moments.}
Blomer \cite[Theorem~2]{Blomer} bounds a second moment over
Hecke--Maass forms in a spectral window of radius one.
Jana \cite[Theorem~2.1]{Jana} evaluates a weighted second
moment over the generic spectrum in rank $n\ge3$, including its
continuous part. His fixed full-level form is $\vartheta_0$-tempered
at infinity with $\vartheta_0<1/(n^2+1)$. The closest comparison
after Cauchy--Schwarz is with Dobrowolski, Jana and Nunes
\cite[Theorems~A and~B, Remarks~1.3 and~1.4]{DJN}. They give a
regularized spectral expansion for the squared modulus of a degenerate
Eisenstein series and derive a partial reciprocity formula.
Their moment estimate assumes the fixed input unramified at finite
places and tempered at infinity. Its error depends on a Ramanujan
exponent. For $n>2$ retaining a single term in the moment does
not reach subconvexity. Here we keep the cuspidal pair fixed and
average over the centralizer.

\paragraph{The rank-three case.}
Our companion paper \cite[Theorems~A and~B]{PW} saves $1/10000$
in the $t$-aspect for $n=3$ and the same power of $Q$ for
$Q=p^{2m}$ at a fixed prime $p\ge11$ unramified for both inputs.
At $n=3$ the respective savings here are $1/98304$ and $1/294912$.
Both proofs use the equal-rank period and a moving direction.
In rank three both lead to a seventh derivative at infinity and
a degree-seven polynomial at $p$. To treat every $n\ge2$, we use
the filtration in \S\ref{sec:5} to handle products of last-row
operators, which enter at the fourth trace.
The dimension calculation in \S\ref{sec:11} treats both parities
of the depth at every fixed prime $p\ge2$, allowing ramification
of either input.

\paragraph{Standard functions and adjacent ranks.}
Nelson \cite[Theorems~1.1 and~1.2]{Nelson} proves subconvexity for
standard $L$-functions over $\mathbb Q$ in the $t$-aspect and under
uniform archimedean parameter growth. Hu and Nelson
\cite[Theorem~1.2, Corollary~1.3 and Remark~1.4]{HN} combine such
growth with local uniformity at square depth. Their corollary treats
twists of square conductor coprime to the fixed conductor, and they
discuss relaxing coprimality. Their support and multiplicity bounds
\cite[Propositions~3.8 and~3.10]{HN} motivate our even-depth
calculation. To apply a standard-function estimate to \eqref{eq:3}
one would need a global automorphic realization of the product.

Yang \cite[Theorem~A]{Yang} treats the $t$-aspect for a unitary pure
isobaric input on $\mathrm{GL}_{n+1}$ against a unitary cuspidal
input on $\mathrm{GL}_n$. The extension to cuspidal pairs of ranks
$m,n$ in \cite[Corollary~1.5]{Yang} requires $m\mid n+1$,
which excludes $m=n\ge2$. Adjoining a character to one input
introduces a standard factor of degree $n$. This raises the
convexity exponent and leaves the problem of division near its zeros.

\paragraph{Consequences of announced results.}
In \emph{The arithmetic tensor curve}, Paper~VII
\cite[Theorems~1.3 and~11.1]{VII} states a comparison for
Rankin--Selberg pairs that identifies local factors and conductors
and implies GRH for the completed functions. The functoriality
statement of Paper~VIII
\cite[Theorem~1.3(i)]{VIII} would give a tensor product compatible
at every place. Multiplying standard $t$-aspect estimates for its
cuspidal constituents would then give a power saving in \eqref{eq:1}.

Pham \cite[Theorem~1.1(b)]{Pham} assumes Theorems~1.1, 1.2 and~11.1
of Paper~VII and Theorems~1.1--1.3, 15.3 and~16.2 of Paper~VIII.
Under these hypotheses his estimate for arbitrary unitary cuspidal
pairs over number fields gives $C^{o(1)}$ at fixed degree as the
analytic conductor $C$ tends to infinity. Applied also to the twisted
pair, this would improve both bounds here. The earlier Hexagon
companion treats regular algebraic polarizable inputs over totally
real or CM fields. The repository \texttt{constantterm/gln}
\cite{gln} contains related declarations on GRH and functoriality.
None of these announcements enters our argument.

\subsection{Inputs to the proof}

We record the results used in addition to classical Fourier analysis,
Lie theory, reduction theory and geometry of numbers.

\begin{itemize}
\item For genericity and uniqueness of Whittaker models see Shalika
  \cite{Shalika}, and for restricted tensor products see Flath
  \cite[Theorem~4]{Flath}. For the equal-rank integral and its
  factorization see Jacquet and Shalika \cite[(4.5) and (4.7)]{JS}.
  We give the unfolding with our measure conventions in \S\ref{sec:2}.
\item At spherical places we use Shintani's formula \cite[p.~181]{Shintani}.
  At the remaining fixed finite places we use the fractional ideal
  theorem of Jacquet, Piatetskii-Shapiro and Shalika
  \cite[(2.7)(ii), pp.~390--391]{JPSS}.
\item The local Langlands correspondence of Harris and Taylor
  \cite{HT} and Henniart \cite{Henniart} preserves the $L$- and
  $\epsilon$-factors of pairs, hence their conductors. For upper
  numbering, the Artin conductor and the ramification theorem of
  local class field theory see Serre \cite[Chapters~IV, VI and~XV]{Serre}.
\item For the two fixed real parities in \eqref{eq:2} we use Jacquet
  \cite[Lemma~2.5 and Theorem~2.7(ii)]{Jacquet}. The generic
  Langlands quotients have irreducible standard modules, and the
  archimedean factor is a finite sum of local integrals with
  $K$-finite data. Theorems~2.1 and~2.3 also give convergence on the
  right and continuity in smooth data.
\item At fixed finite level, smooth cuspidal vectors are rapidly decreasing
  on Siegel sets, continuously in the smooth topology, upon removal of
  the split center. See the seminorm estimate of Miller and Schmid
  \cite[Theorem~2.24]{MS} in the preprint numbering.
  We apply this on the finitely many arithmetic quotients at that level.
  We take no estimate uniform in the level from this result.
\end{itemize}

The invariant restriction norm and availability of compact smooth
restrictions needed here are proved below for these global representations.

\section{Period, duality and unfolding}\label{sec:2}

Write $G=\mathrm{GL}_n$, $H=\mathrm{GL}_r$ embedded by
$h\mapsto [h]=\operatorname{diag}(h,1)$, $Z$ for the center of $G$,
$N_j$ for the upper unitriangular subgroup of $\mathrm{GL}_j$,
$e=e_n=(0,\ldots,0,1)$, and $g^*=g^{-t}$ (inverse transpose).
All row spaces use additive measures self-dual for the standard character
$\psi$ of $\mathbb A/\mathbb Q$ with $\psi_\infty(x)=e^{2\pi i x}$.
Write $\psi$ on $N_j$ for its composition with the sum on the first
superdiagonal. Use volume one on finite maximal compact subgroups
of general linear groups and on finite unit groups, and compatible
quotient measures. Fixed measure constants are positive and immaterial.
Take pure smooth cusp forms $\phi_i$ with factored Whittaker functions
$W_i$ for $\psi,\psi^{-1}$, respectively. Normalize the factorizations
once, giving the spherical Whittaker functions value 1 at the identity
almost everywhere. With other components fixed, varying one local vector
changes the global norm by exactly the corresponding local norm ratio,
by unitarity of the tensor product realization. To see explicitly
why smooth vectors at infinity are allowed in this factorization,
fix the finite vectors. Evaluation of the global Whittaker functional
is integration of the cusp form against the character over the compact
$N_n(\mathbb Q)\backslash N_n(\mathbb A)$. It is continuous on smooth
vectors by continuity of the cuspidal realization on compacta.
Consequently the pure tensor identity on the dense subspace of
$K_\infty$-finite vectors extends to the smooth space. Here
$K_\infty=O(n)$, and for a finite place $v$ use
$K_v=\mathrm{GL}_n(\mathbb Z_v)$ in \S\S\ref{sec:2}--\ref{sec:3}.

Use $\chi=|\cdot|_{\mathbb A}^{it}$ in \eqref{eq:1}, and the given character
in \eqref{eq:2}. Put $\omega=\omega_{\Pi_1}\omega_{\Pi_2}\chi^n$ and
$[G]=Z(\mathbb A)G(\mathbb Q)\backslash G(\mathbb A)$.
For a factorizable Schwartz function $\Phi$ define
\begin{equation}
\begin{aligned}
 E_\Phi(g,s)&=|\det g|^s
 \int_{\mathbb Q^\times\backslash\mathbb A^\times}
 \sum_{0\ne x\in\mathbb Q^n}\Phi(zxg)\omega(z)|z|^{ns}\,d^\times z,\\
 P_\Phi(s)&=\int_{[G]}\phi_1(g)\phi_2(g)\chi(\det g) E_\Phi(g,s)\,dg.
 \end{aligned}
\tag{4}\label{eq:4}
\end{equation}
The central character of $E_\Phi$ is $\omega^{-1}$, so the integrand
descends.

A representative has $g_f\in\prod_\ell \mathrm{GL}_n(\mathbb Z_\ell)$
and $g_\infty=G_0$ with $|\det G_0|=1$. Indeed take a $\mathbb Z$-basis
of the lattice of rows integral after multiplication by $g_f$ and
rescale at infinity. In such a representative take $z=(\rho,u)$,
$\rho>0$, $u\in\widehat{\mathbb Z}^{\times}$, using rational scalars
to clear the finite valuations and the real sign.
The measures are
$d^\times \rho=d\rho/\rho$ and probability measure $du$.
Use Fourier kernel $\psi(xy^t)$. For $a_*>0$, the part of \eqref{eq:4} with
$\rho<a_*$ is replaced by Poisson summation and inversion by
\begin{equation}
\begin{aligned}
  &\int_{\rho>a_*^{-1}}\int
   \sum_{0\ne x\in\mathbb Q^n}\widehat\Phi((\rho,u)xg^*)
         \omega(\rho,u)^{-1} \rho^{n(1-s)}\,du\,d^\times \rho\\
   &\qquad{}+ \int_0^{a_*}\int
   \big(\rho^{-n}\widehat\Phi(0)-\Phi(0)\big)
   \omega(\rho,u) \rho^{ns}\,du\,d^\times \rho .
\end{aligned}
\tag{5}\label{eq:5}
\end{equation}
The zero terms are continued as elementary powers divided by affine
functions of $s$. In particular the poles have real part 0 or 1.
For trivial character the residue at 1 is $\widehat\Phi(0)/n$ in
these measures. Both nonzero sums with their cutoffs converge locally
normally in $s$, with polynomial lattice-height growth. In fact the
finite supports restrict rows to a fixed fractional lattice for fixed
data, and packing at the shortest-vector scale bounds the number of
rows of norm $\le R$ by $O((1+R/\lambda_1)^n)$, with no nonzero
ones below $\lambda_1$, after the fixed rescaling. Apply real Schwartz
decay to dyadic shells, for the lattice or its dual. The inverse minima
are bounded by the operator norms of $G_0^{\pm1}$ on a Siegel set.
This justifies continuation under the cuspidal integral and the residue
calculation there, with bounds continuous in the smooth and Schwartz
seminorms for fixed finite data.

For $\Re s$ sufficiently large, up to a fixed measure normalization,
\begin{equation}
\begin{aligned}
  P_\Phi(s)&=\prod_v Z_v(s),\\
   Z_v(s)&=\int_{N_n(F_v)\backslash G(F_v)}
   W_{1,v}(g)W_{2,v}(g)\chi_v(\det g)\Phi_v(eg)|\det g|_v^s\,dg .
\end{aligned}
\tag{6}\label{eq:6}
\end{equation}
Here $F_v=\mathbb Q_v$. In each leading block of size $j$ write
$U_j$ for the unipotent subgroup with possible off-diagonal entries
only above the diagonal in column $j$, and $P_j$ for the stabilizer
of the last basis row. The scalar integral first removes the center quotient, since
$\phi_1(zg)\phi_2(zg)\chi(\det(zg))=
\omega(z)\phi_1(g)\phi_2(g)\chi(\det g)$.
Unfold nonzero rows with stabilizer the mirabolic $P_n$ fixing $e$.
This leaves an integral over $P_n(\mathbb Q)\backslash G(\mathbb A)$
with test $\Phi(eg)$ and determinant power $|\det g|^s$.
On the last-column unipotent
$U_n(\mathbb Q)\backslash U_n(\mathbb A)$, Fourier orthogonality
pairs opposite frequencies, with zero removed by cuspidality.
The nonzero orbit under $\mathrm{GL}_r(\mathbb Q)$ unfolds to
$\psi(\pm u_{r,n})$ and stabilizer $P_r(\mathbb Q)$. Continue down
to $U_2$ inside the upper left blocks, with no further step when $n=2$.
At step $j$ the new zero frequency gives the constant term along the radical of
type $(j-1,n+1-j)$, since all already retained characters involve
rows $\ge j$ and are trivial on that radical. Its vanishing follows
by integrating the rectangle of entries with row $<j$ and column
$\ge j$ first. More explicitly the product of the column groups
from $j$ through $n$ consists of block matrices
$\left(\begin{smallmatrix} I_{j-1}&X\\0&u\end{smallmatrix}\right)$,
$u\in N_{n-j+1}$. Its rectangle subgroup is normal and the retained
characters factor through $u$. The triangular changes between column
coordinates and block coordinates preserve Haar measure. Thus the
inner average over the rectangle is a cuspidal constant term.
This leaves the two full Whittaker functions on
$N_n(\mathbb A)\backslash G(\mathbb A)$, giving \eqref{eq:6}.

For a cusp form and its conjugate, trivial twist and nonnegative
Schwartz function the steps are Parseval identities with nonnegative
summands. They are valid for real $s>1$ by Tonelli and finiteness
of \eqref{eq:4}. In particular one can separate \emph{one place from all others}
without evaluating any infinite product. For general data one can
majorize $|\Phi|$ by a nonnegative factorizable Schwartz function
and use Cauchy--Schwarz with these two positive unfoldings at each
Fourier step. This also gives absolute convergence of the unfolded
integral on the right. The Euler product there follows by exhausting
the adelic quotient by the restricted products with compact factors
outside a growing finite set. At a spherical place on the compact
part of the quotient the normalized Whittaker product, determinant
weight and lattice test are all 1 and that part has volume 1.

At a good place $\ell$ take the standard lattice indicator. On
$\operatorname{diag}(\ell^{\mu_1},\ldots,\ell^{\mu_n})$, the spherical
Whittaker functions vanish unless $\mu_1\ge\cdots\ge\mu_n$ and the
row test requires $\mu_n\ge0$. The opposite signs have the same
spherical values on this diagonal, by conjugation with alternating
unit signs. Shintani's formula gives the two Schur polynomials
$s_\mu(\alpha),s_\mu(\beta)$ times the square root of the upper
Borel modulus in each case. The two square roots cancel the inverse
modulus in Iwasawa measure. Thus for $X=\chi_\ell(\ell)\ell^{-s}$,
\[
Z_\ell(s)=\sum_{\mu_1\ge\cdots\ge\mu_n\ge0}
       s_\mu(\alpha)s_\mu(\beta)X^{\sum_i\mu_i}
       =\prod_{i,j}(1-\alpha_i\beta_j X)^{-1}.
\]
The last identity follows by multiplying by both Vandermondes and
summing the alternants by Cauchy--Binet with exponents $\mu_i+n-i$.
This gives $X^{-N}\det((1-X\alpha_i\beta_j)^{-1})$ and the Cauchy
determinant gives the product. The coefficient identities extend to
coinciding parameters by polynomiality.

At each fixed bad finite place (excluding the twisting prime in \eqref{eq:2})
use a finite linear combination of local integrals with
Laurent polynomial coefficients giving the untwisted local factor.
This is the fractional ideal theorem. An unramified twist replaces
$\ell^{-s}$ by $\chi_\ell(\ell)\ell^{-s}$ everywhere, including in
those coefficients. They remain bounded on $\Re s=1/2$.
Products of these combinations are finite sums of global periods.
All local identities are used first on the right, then as identities
of meromorphic functions. This avoids any assumption on the values
of individual bad factors at the center.

We will disintegrate \eqref{eq:6} in the last row. On $x=z(\xi,1)$ with $\xi\in F_v^r$ use
$k(\xi)=I+\sum_{i=1}^r \xi_i E_{ni}$ and write, modulo $U_n$,
$g=z[h]k(\xi)$. Then
\begin{equation}
dg=b_v|\det h|_v^{-1}\,dh\,d^\times z\,d\xi,\qquad
 h\in N_r(F_v)\backslash H(F_v),\quad b_v>0.
\tag{7}\label{eq:7}
\end{equation}
Indeed remove the first $r$ entries of the last column using
$U_n$, with Jacobian $|z|^r$. The upper block $B$ left over gives
$|\det B|^{-1}d^\times B$ from the matrix Haar density
$|\det g|^{-n}d_{\mathrm{add}}g$, with a remaining factor $|z|^{-1}dx$.
Use $B=zh$ and $dx=|z|^r dz\,d\xi$ and quotient by $N_r$.
An equivalent polar formula uses $g=\rho[h]k$ with $k\in K_v$ maximal
compact, $\rho>0$ at infinity or $\rho=p^j$ at $p$, and measure proportional to
$|\det h|^{-1}dh\,dk\,d^\times \rho$ with counting measure for $j$.
Indeed $K_v$ acts transitively on the unit sphere at infinity and
on the rows primitive at $p$ in the finite case. After removing
$U_n$, the stabilizer changes $h$ by a right compact factor.
The radial measure follows by scalar invariance.

\section{Compact restrictions, the norm and the height}\label{sec:3}

The positive unfolding has two uses. Its residue gives the restriction
norm, and a small shift to the right controls the height. Both
arguments pair a cusp form with its own conjugate.

Fix $v=\infty$ or $p$ and either sign of the Whittaker character.
Every smooth function on $H(F_v)$ with that $N_r$-equivariance and
compact support modulo $N_r$ occurs as $W([h])$. Moreover, up to
one fixed positive factor, the unitary norm is
\begin{equation}
\|W\|_{\mathrm{res}}^2=\int_{N_r(F_v)\backslash H(F_v)}
                     |W([h])|^2\,dh .
\tag{8}\label{eq:8}
\end{equation}
In particular restriction is injective. Smooth at a finite place
means locally constant with an open stabilizer for vectors.

\paragraph{Construction of restrictions.} Suppress $v$ and put
$F=F_v$ and $W_V(g)=\ell(\pi(g)V)$, where $\ell$ is the Whittaker
functional.
All smaller general linear groups are embedded in the top left.
For $1\le j\le r$, let $u_j(b)$ be the unipotent with column $b$
above the diagonal in column $j+1$. If $V(x)$ is a smooth compactly
supported vector-valued function of a row $x\in F^j$, there is a single
smooth vector $V_*$ satisfying
\begin{equation}
W_{V_*}(g)=W_{V(e_jg)}(g),\qquad g\in\mathrm{GL}_j(F).
\tag{9}\label{eq:9}
\end{equation}
Here $e_j$ is the last row of the $j$-dimensional identity. In fact
write $V(x)=\int\psi(\sigma xb)\widetilde V(b)\,db$ by Fourier
inversion for the sign $\sigma=\pm1$. Take
$V_*=\int\pi(u_j(b))\widetilde V(b)\,db$ and use
$g u_j(b)=u_j(gb)g$. At infinity the transform decreases rapidly
in every smooth seminorm. Moving Lie derivatives through $u_j(b)$
costs only polynomial factors by its adjoint action and unitarity.
Thus the integral converges in smooth vectors. At $p$ the integrals
use locally constant data of compact support in finite-dimensional
spans and reduce to finite sums. The construction preserves smooth
dependence and compact support in any additional parameters.

Induct on $j$ with extra smooth parameters in a compact set, requiring
jointly compact support modulo $N_j$. For $j=1$ choose
$W_{V_0}(1)=1$. For a target $f\in C_c^\infty(F^\times)$ use
\[
V(x)=f(x)\pi(\operatorname{diag}(x^{-1},1,\ldots,1))V_0
\]
on $F^\times$, extended by zero. The support stays away from zero.
Thus \eqref{eq:9} gives $W_{V_*}(\operatorname{diag}(x,1,\ldots,1))\allowbreak
=f(x)W_{V_0}(1)=f(x)$.

For $j>1$ cover the compact last-row projection by finitely many
charts $U_\alpha$ in $F^j\setminus\{0\}$ with sections $s_\alpha(x)$
having last row $x$. Use a partition $\eta_\alpha$ with compact
supports in these charts and choose $\tilde\eta_\alpha\in C_c^\infty(U_\alpha)$
equal to one on $\operatorname{supp}\eta_\alpha$. Write
$g=u_{j-1}(b)\operatorname{diag}(g',1)s_\alpha(x)$ in size $j$.
The values of the target $f$ at $\operatorname{diag}(g',1)s_\alpha(x)$
determine it in this chart by equivariance. Apply induction in $g'$
to these values multiplied by $\eta_\alpha(x)$, extended by zero
in the parameter $x$. The supports are jointly compact modulo
$N_{j-1}$ since these are product coordinates on the quotient over
the chart. Denote the resulting vector family by $V'(x)$. In \eqref{eq:9} use
\[
V(x)=\pi(s_\alpha(x)^{-1})\tilde\eta_\alpha(x)V'(x)
\]
extended by zero outside $U_\alpha$. The section cancels in \eqref{eq:9} and
left equivariance restores the factor from $u_{j-1}(b)$. Summing
realizes $f$. Every projection and partition can be taken on the
joint compact support for all extra parameters. This proves the
construction up to $j=r$.

\paragraph{Proof of \eqref{eq:8}.} Fix the data of a nonzero pure cusp tensor away
from $v$ and vary its smooth vector $V$ at $v$. Use the positive
unfolding with a Gaussian and lattice indicators away from $v$
as applicable. At $v$ take a nonnegative radial cutoff supported
away from zero, times a smooth function of the direction $e k$ on
the unit sphere or the rows primitive at $p$. Use the unit shell at $p$. For
$\epsilon>0$ put
\[
A_\epsilon(V,k)=
 \int_{N_r\backslash H}|W_V([h]k)|^2|\det h|^\epsilon\,dh .
\]
By \eqref{eq:5}, \eqref{eq:6} and the polar version of \eqref{eq:7}, there is a positive
$B_\epsilon$ independent of $V,k$ and the angular test such that
for every smooth $F$ on $K_v$,
\begin{equation}
\lim_{\epsilon\downarrow0} B_\epsilon\int_{K_v}
        F(k)A_\epsilon(V,k)\,dk
       =\|V\|_{\pi}^2\int_{K_v} F(k)\,dk .
\tag{10}\label{eq:10}
\end{equation}
Indeed multiply the positive period at $1+\epsilon$ by $\epsilon$.
Its limit is the integral of the Schwartz function times the global
squared norm, up to the fixed residue constant. In the local
Schwartz integral this angular dependence is precisely
$\int_{K_v}F(k)\,dk$ times a fixed positive radial mass, since the
additive measure on each sphere is invariant under $K_v$. Absorb into
$B_\epsilon$ the away integral, the radial factor, $\epsilon$ and
the fixed normalizations. These factors are positive and finite,
as seen using a reference vector nonzero on restriction and the
constant angular test. More explicitly, for a nonzero reference
tensor the original positive period is finite and strictly positive.
In the normalized representative the row $e$ is primitive at all
finite places, and the integral of the nonzero nonnegative radial
test over the real scalar is positive. Thus both factors separated
by Tonelli are finite and strictly positive.
For $F$ on the group one first averages over the left stabilizer
of $e$ because $A_\epsilon$ is invariant under it, by the change
of $h$ in \eqref{eq:7} and the unitary left character. Linearity extends
the result from nonnegative tests.

The weak limit in \eqref{eq:10} still has to be evaluated at $k=1$.
At $p$ take the normalized indicator of an open subgroup fixing $V$.
At infinity we need equicontinuity. Apply Sobolev
embedding on $K_\infty$ to the function of $k$ with values in
$L^2(N_r\backslash H,dh)$ given in a measurable section by
\[
B_\epsilon^{1/2}|\det h|^{\epsilon/2} W_V([h]k).
\]
Its $L^2$ derivatives of any fixed order are uniformly bounded by
\eqref{eq:10} with $F=1$ applied to the appropriate right derivatives of $V$.
For a pointwise justification first restrict $h$ to compact subsets
of the quotient. The same bounds apply there, giving uniform sup
and Lipschitz bounds independent of the truncation, by Sobolev of
order greater than $1+\dim(K_\infty)/2$. Exhaust the quotient
and pass to the limit in norms and differences by monotone convergence.
Thus $B_\epsilon A_\epsilon(V,\cdot)$ is uniformly bounded and
equicontinuous. Smooth approximate identities in \eqref{eq:10} give the
limit $\|V\|_\pi^2$ at 1. By the compact restriction construction
we can use one vector for which $A_\epsilon(V,1)$ has a finite
strictly positive limit. Hence $B_\epsilon$ has a finite positive
limit. For every other $V$, pass to the limit on $|\det h|\le1$
by monotone convergence, and on its complement by domination at
one fixed small positive $\epsilon$. This proves \eqref{eq:8}.
We use \eqref{eq:8} as the local norm from now on.

\paragraph{Height.} Set $\Lambda=\mathbb Z^nG_0$, $\Lambda^*=\mathbb Z^nG_0^{-t}$,
with Euclidean successive minima, and write
\begin{equation}
K_0=\max(1,\lambda_1(\Lambda)^{-1},\lambda_1(\Lambda^*)^{-1}),
 \qquad \mathcal H=K_0^n .
\tag{11}\label{eq:11}
\end{equation}
These are independent of the normalized representative. After removal
of a rational scalar matching the finite scalar valuations, a change
of representative acts by a unimodular integral matrix and a real
scalar of absolute value 1. Right translation by a bounded real set
with bounded inverses and determinant one changes $\mathcal H$ by
bounded factors. Finite right maximal compact translations preserve it.

For a smooth vector $V$ with fixed other components suppose, for
some $A_0>0$, that in the real case
$\|D V\|\ll A_0 T^j$ for all words of length $0\le j\le N$ in
the right matrix derivatives, $T=q^2\ge1$. In the finite case
suppose $\|V\|\le A_0$ and it is fixed by $1+Q M_n(\mathbb Z_p)$,
$Q=p^\iota q^2$, $q=p^m$. For the associated cusp form we have in either case
\begin{equation}
\int_{[G]} |\phi_V(g)|^2\mathcal H(g)^{1+\epsilon}\,dg
       \ll_\epsilon A_0^2 q^{2N\epsilon},\qquad 0<\epsilon<1 .
\tag{12}\label{eq:12}
\end{equation}
Use the positive series $E_0$ of \eqref{eq:4} with trivial character, the
Gaussian and lattice indicators. At $s=1+\epsilon$ it is a positive
constant times $\sum_{0\ne x\in\mathbb Z^n}\|xG_0\|^{-ns}$, by scalar
integration. Therefore $1+E_0(g,s)+E_0(g^*,s)$ majorizes
$\mathcal H^s$ up to a constant. Unfolding $E_0(g,s)$ leaves at
the varying place a fixed radial factor times
$\int_{K_v} A_\epsilon(V,k)\,dk$, with away factor fixed and finite
as in \eqref{eq:10}.

At infinity the exponent zero integral is \eqref{eq:8}. At exponent 2 the
integral is bounded by a constant times the sum of squared norms of
words up to length $N$. Indeed in Iwasawa coordinates with positive
diagonal $a_1,\ldots,a_r,a_n=1$ and final orthogonal matrix, put
$t_j=a_j/a_{j+1}$. Differentiating a simple left Whittaker character
at the diagonal times the orthogonal factor, and moving the derivative
to the right, gives
$2\pi t_j |W|\ll\sum_{a,b}|D_{ab} W|$.
One may remove the initial upper unipotent by equivariance, also
for right derivatives. Iterate for $|\det h|=\prod_{j=1}^r t_j^j$,
square and use \eqref{eq:8}. H\"older gives $A_0^2 T^{N\epsilon}$.
At $p$, normality preserves the stated invariance under right compact
translations. Testing simple root entries in $Q\mathbb Z_p$ after
the compact conjugation forces $|t_j|_p\le Q$ on the support.
Thus $|\det h|_p\le Q^N\ll_{n,p} q^{2N}$ and \eqref{eq:8} suffices.
Finally change variables $g\mapsto g^*$ for the dual term. This
automorphism preserves the quotient measure and takes the fixed
cuspidal realization to another fixed one, preserving pure tensors,
intertwining Lie derivatives with the negative transpose and
preserving the congruence subgroup. The argument just given applies
to that realization, proving \eqref{eq:12}.

\section{Counting through the cusp}\label{sec:4}

Take $J=G_0$ or $G_0^{-t}$ and write $\Lambda_J=\mathbb Z^n J$. Put
\begin{equation}
\begin{gathered}
  a_i'=\min(i,n-i),\quad b_0=\lfloor n/2\rfloor,\\
   N_\rho(R)=\sum_{i=1}^n R^i K_0^{a_i'}\rho^{i-1},\qquad
   N(R)=N_1(R).
\end{gathered}
\tag{13}\label{eq:13}
\end{equation}
The ball of radius $CR$ centered at the origin contains
$O_C(N(R))$ nonzero points of $\Lambda_J$. In a box centered at
the origin of length $O(R)$ and transverse widths $O(R\rho)$,
$0<\rho\le1$, the count of nonzero points is $O(N_\rho(R))$,
also after uniformly bounded linear changes of coordinates with
bounded inverses. If $q=p^m$ and the coefficient row must reduce
into a prescribed free rank-one direct summand of $(\mathbb Z/q)^n$,
the count of nonzero points in the same ball is $O_C(N_{1/q}(R))$.
This includes rows whose reductions do not generate the summand.

Indeed a nonzero decomposable integral $i$-vector is an integer
multiple of a primitive volume element of its rational span. Intersect
the span with $\mathbb Z^n$ and complete a basis of this saturated
sublattice to an integral unimodular basis to see this. After applying
$\bigwedge^i J$ the norm is $\gg K_0^{-i}$ by the minimum bound
and Minkowski in that span. By the minor formula its Hodge dual is
the image under $\bigwedge^{n-i}J^{-t}$ of the integral decomposable
Hodge dual before the change, up to sign. Thus we also get
$\gg K_0^{-(n-i)}$, including norm at least one in top degree.
Rescaling the real box to unit size expands $i$-volumes by at least
a constant times $R^{-i}\rho^{1-i}$ by singular values. In the
finite refinement write each row as a multiple of the same lift
plus $q$ times an integral row. Every $i$-fold wedge is divisible
by $q^{i-1}$. The quotient is again integral and decomposable, so
one gains $q^{i-1}$ in the volume bound.

For any full lattice the number of its nonzero points in the unit
ball centered at the origin is
$\ll\sum_{i=1}^n(\lambda_1\cdots\lambda_i)^{-1}$.
Indeed, if there are any such points, let $j$ be the dimension of
their span. Choose $j$ independent points among them. Rounding in
this basis gives covering radius $O(1)$ for the sublattice they
generate, hence also for the full lattice in that span. Compare the
volumes of its Voronoi cells with that of a fixed enlarged ball and
apply Minkowski's second theorem in the span. The preceding volume
bounds for independent successive-minima vectors now give the
counts following \eqref{eq:13}.

Write $B_R=\max(1,R/q)$. On occupied ranges $R\gg K_0^{-1}$,
\begin{equation}
\begin{aligned}
 R^{-n}N(R)N_{1/q}(R)&\ll B_R^n(K_0^n+qK_0^{b_0}),\\
 R^{-n}N(R)N_{1/q}(R)&\ll B_R^n q^{1-a}\mathcal H
 \quad\text{if }R\le q^{1-a}\ \text{or } K_0\ge q^a.
 \end{aligned}
\tag{14}\label{eq:14}
\end{equation}
For terms indexed by $i,j$ with $i+j<n$ use
$R^{i+j-n}\ll K_0^{n-i-j}$ and $a_i'+a_j'\le i+j$.
Otherwise
$R^{i+j-n}q^{1-j}\le B_R^n q^{i+1-n}$ and
$a_i'+a_j'\le2b_0\le n$. Only $i=n$ costs a positive power of $q$.
Its radial factor is $R(R/q)^{j-1}$ and its height exponent is at
most $b_0\le n-1$. This gives both improvements. We also have
$N_{1/q}(R)\ll B_R^n q K_0^{b_0}$ and
$N_{\Delta/q}(R)\le\Delta^r N_{1/q}(R)$.

\section{Real Whittaker vectors and the central equations}\label{sec:5}

Take $T=|t|=q^2$ large, $c=t/T$, $\lambda=iT$, $\hbar=\lambda^{-1}$.
The following integral polynomial identities also apply at finite places.
Put
\begin{equation}
\begin{gathered}
  \theta=\sum_{j=1}^r E_{j+1,j},\qquad
   v_j=-\binom n{j-1}(-c)^{n+1-j}\quad(1\le j\le n),\\
   w=(v_1,\ldots,v_r),\qquad A=\theta+ve,
\end{gathered}
\tag{15}\label{eq:15}
\end{equation}
where $v$ is a column. This companion matrix has characteristic
polynomial $X^n-\sum_j v_j X^{j-1}=(X-c)^n$. Indeed it shifts the
first basis column successively through the basis and sends the
last one to $v$. In particular $v_1=(-1)^{n-1}c^n$ and $v_n=nc$.

Use $(\sigma,\kappa)=(1,c)$ for the first representation and
$(-1,0)$ for the second. Write $s_0=T/(2\pi)$,
$\mathbf a=\operatorname{diag}(s_0^r,\ldots,s_0)$.
On the open cell of $H(\mathbb R)$ parametrized by $u b$ with
$u\in N_r$ and $b$ invertible lower triangular, prescribe
\begin{equation}
W([\mathbf a u b])=C_T\exp\left(i\sigma T\sum_{j<r}u_{j,j+1}\right)
 |\det(\mathbf a b)|^{-i\kappa T} f(q(b-I)).
\tag{16}\label{eq:16}
\end{equation}
Use a common real nonzero smooth bump in the $N$ lower triangular
coordinates supported in a small ball, extending the restriction by
zero off the cell. The root ratios of $\mathbf a$ ensure the required
equivariance. By \S\ref{sec:3} these restrictions occur and we choose $C_T>0$
making both norms one. In fact
$C_T\asymp s_0^{\frac12\sum_{i<j\le r}(j-i)} q^{N/2}$
by the quotient Jacobian $\prod_{i<j\le r}s_0^{i-j}$ for left
translation by $\mathbf a$ and the section volume $\asymp q^{-N}$.

A bounded family means \eqref{eq:16} with the same $C_T$ and complex bumps in
a bounded subset of $C_c^\infty$ with that fixed support. Write
$O_*(B)$ for $B$ times such a family. All derivatives in $q(b-I)$
must be bounded after removing the common phase and $C_T B$.
By \eqref{eq:8} the norm is $O(B)$.

\paragraph{Derivatives along the centralizer.}
Write $D_{ij}=d\pi(E_{ij})$ for right differentiation,
$V_j=D_{nj}$ for $j\le r$, and
$X_l=d\pi(\theta^l)=\sum_{i=1}^{n-l}D_{i+l,i}$ for $1\le l\le r$.
We will use the bounds
\begin{equation}
\begin{array}{ll}
 D_{ij}W=O_*(T)&\text{on both families},\\
 (V_j-\lambda w_j)W=O_*(q)&\text{on the first},\\
 V_j W=O_*(q),\quad X_l W=O_*(1)&\text{on the second}.
 \end{array}
\tag{17}\label{eq:17}
\end{equation}
These estimates on families can be iterated in any order within
the respective list. The essential gain is $X_lW=O_*(1)$ on the
second family. An $O_*(q)$ bound would lose a power of $q$ in
the Sobolev estimate leading to \eqref{eq:29}.

\subsection{Elimination at a Whittaker functional}

Use $L_{ij}=\hbar D_{ij}$, $Y_j=L_{nj}$ and
$\mathcal L(W)=W([\mathbf a])$. In the universal enveloping algebra,
$C_k=\operatorname{tr}(D^k)$ with products in cyclic order is central.
Indeed the derivation $[D_{ab},\,\cdot\,]$ sends $D_{ij}$ to
$\delta_{bi}D_{aj}-\delta_{ja}D_{ib}$, and by induction the same
entry formula holds for $D^k$, as the two inner terms cancel on
matrix multiplication. Taking the trace gives zero. By the
infinitesimal character of the fixed irreducible representation
$C_k$ acts by a scalar $\zeta_k$. Consequently
\begin{equation}
\begin{gathered}
  \operatorname{tr}(L^k)=\hbar^k\zeta_k,\qquad
   [L_{ij},L_{ab}]=\hbar(\delta_{ja}L_{ib}-\delta_{bi}L_{aj}),\\
   \mathcal L L_{ij}=\sigma\mathbf1_{j=i+1}\mathcal L\quad(i<j).
\end{gathered}
\tag{18}\label{eq:18}
\end{equation}
The last equality follows by conjugation by $[\mathbf a]$, including
$i=r,j=n$. The sign is the sign of the left character.

We prove functional identities on \emph{all} smooth vectors
\begin{equation}
\mathcal L Y_j=\mathcal L Q_j,\qquad 1\le j\le r,
\tag{19}\label{eq:19}
\end{equation}
where $Q_j$ is a polynomial in $\hbar$ and ordered products of
$L_{ab}$ with $b\le a\le r$, with coefficients depending only on
$\sigma$ and the $\zeta_k$. Give $L_{ab}$ weight $1+a-b$,
$\hbar$ weight one, and scalars weight zero. The weight of $Q_j$
will be $n+1-j$.

The substitution in \eqref{eq:19} is valid at the left edge of a word,
immediately after $\mathcal L$. For $n\ge4$, ordering the fourth
trace and evaluating its simple upper letters already produces
$Y_r^2$. After the first substitution we must commute $Q_r$ past
the remaining $Y_r$ before using \eqref{eq:19} again. The weight
tracks the resulting commutator.

Order the letters with strict uppers first, then $Y$, then lower
triangular letters in size $r$, then $L_{nn}$, with any fixed order
within classes. We proceed by induction over $k=2,\ldots,n$.

\begin{enumerate}
\item Expand $\operatorname{tr}(L^k)-\hbar^k\zeta_k$ and put every
   word in PBW order by $AB=BA+[A,B]$. Length drops in each
   commutator and inversions drop in the swapped term. Evaluate
   the initial upper letters by \eqref{eq:18}. Replace the final $L_{nn}$
   by $\hbar\zeta_1-\sum_{i\le r}L_{ii}$ and restore lower order.
   This last replacement is an operator identity. Weight is preserved
   even by the upper evaluation because surviving upper letters
   have weight zero.
\item Each cycle has weight $k$. Remaining letters have positive weight.
   The only last-row letter of weight $k$ is $Y_{n+1-k}$ alone.
   Its coefficient is
\begin{equation}
k\sigma^{k-1}.
\tag{20}\label{eq:20}
\end{equation}
   A commutator would already cost one $\hbar$. Without commutators
   there are just the $k$ cyclic starts of the return path by $k-1$
   simple upper edges following the specified lower step.
\item Set aside this pivot. Each other last-row letter has smaller
   weight. In each remaining ordered word starting with such a letter
   replace that \emph{first} letter using \eqref{eq:19} at lower weight, with
   the whole suffix acting on the vector. Restore PBW order and
   repeat. Lower triangular brackets stay lower triangular, and
   the brackets between the smaller block and $Y$ are again in $Y$.
   New commutators raise the power of $\hbar$, so cannot create the
   pivot. Along a branch without an extra $\hbar$ the number of
   last-row letters strictly decreases. Since the power of $\hbar$
   is bounded by $k$, this terminates. Solving the resulting equation
   by taking the negative remainder divided by \eqref{eq:20} proves \eqref{eq:19}.
\end{enumerate}

For example with $d_i=L_{ii}$ and $d_n$ eliminated, the quadratic
equation gives
\begin{equation}
Q_r=-\sum_{i<r}L_{i+1,i}
 +\frac{\hbar^2\zeta_2-\sum_{i=1}^n d_i^2-
       \hbar\sum_{i=1}^n(2i-n-1)d_i}{2\sigma}.
\tag{20a}\label{eq:20a}
\end{equation}
For $i<j$ the two terms of the transposition give
$2L_{ij}L_{ji}+\hbar(d_j-d_i)$. For the square in the fourth trace
the two successive substitutions give
$\mathcal L Y_r^2=\mathcal L Q_rY_r
=\mathcal L(Q_r^2+[Q_r,Y_r])$.
Here $[L_{ab},Y_j]=-\hbar\delta_{ja}Y_b$ for $a,b\le r$,
which also fixes the sign of the correction.

Modulo $\hbar$ the variables commute. Thus the $Q_j$ uniquely
complete the last row of a matrix whose upper triangle has simple
entries $\sigma$ and other strict uppers zero, whose lower triangle
in size $r$ is given and whose final diagonal entry is minus the
other diagonal sum, so that the first $n$ power traces vanish.
Uniqueness follows at each weight from \eqref{eq:20}. The constant terms are
zero, and the linear terms in the given lower triangle are
\begin{equation}
Q_{n-l}^{\mathrm{lin}}=-\sum_{i=1}^{r-l}L_{i+l,i},
                        \qquad 1\le l\le r.
\tag{21}\label{eq:21}
\end{equation}
Indeed in the trace of length $l+1$ a single lower step must have
distance $l$. Every such step has the same coefficient
$(l+1)\sigma^l$, and the empty sum is zero. Thus in the commuting
symbol of $\mathcal L\hbar X_l$, the last-row term \eqref{eq:21}
cancels the linear contribution from the smaller block.

\subsection{\texorpdfstring{F\kern0.04em r}{Fr}om evaluation to a uniform differential bound}

Apply \eqref{eq:19} to $\pi([b])W$. Conjugating a last-row unit gives
$[b]^{-1}E_{ni}[b]=\sum_j b_{ij}E_{nj}$. Thus
\begin{equation}
\sum_j b_{ij}(Y_jW)([\mathbf a b])=\mathcal L Q_i\pi([b])W .
\tag{22}\label{eq:22}
\end{equation}
On the right, lower words are just derivatives of the restriction
at products $\exp(t_1E_1)\cdots\exp(t_jE_j)b$ in the lower section,
each derivative scaled by $\hbar$. More explicitly, in the variable $B=q(b-I)$ the scaled derivative
along $\exp(tE_{ij})b$, after removal of the common phase, is
\[
-\kappa\delta_{ij}+
 \hbar q\sum_{u\ge v}(E_{ij}(I+B/q))_{uv}\,\partial_{B_{uv}} .
\]
The differentiation of products of exponentials uses the corresponding
composition in reverse order on the function of $b$. Thus each letter
can be replaced by $-\kappa\delta_{ij}$ up to a differential operator
of size $O(1/q)$ with all rescaled coefficient derivatives. Products
have the same substitution rule by successive differentiation. In particular for $\kappa=0$
a word of length $j$ costs $O_*(q^{-j})$ there. These calculations
are local in $b$, so the right sides vanish off the support. The
open cell is dense and all right derivatives have the original left
equivariance. Hence solving \eqref{eq:22} gives the asserted support globally.

For the first packet substitute $-c$ on the first $r$ diagonal
entries and zero below them, with $\sigma=1$. The unique trace
completion is $(A-cI)^t$ by \eqref{eq:15} and Newton's identities, so its
last row before the diagonal is $w$. Since $b^{-1}=I+O(1/q)$ with the corresponding
rescaled estimates, this proves the second line of \eqref{eq:17}. For the
second packet \eqref{eq:21} gives the answer up to $O_*(q^{-2})$ in scaled
units, since every discarded term has two lower letters or a factor
$\hbar$. Multiplication by $b^{-1}$ changes these $O_*(q^{-1})$
expressions by $O_*(q^{-2})$. Replacing left lower derivatives
at $b$ by right ones in the linear terms also costs $O_*(q^{-2})$,
since their tangent coefficients differ by $O(1/q)$ and there is
no determinant phase. After multiplication by $\lambda$ this is
precisely the cancellation in all $r$ operators $X_l$ of \eqref{eq:17}.

For an upper-left derivative factor $b\exp(tE_{ij})=u(t)b(t)$
in the cell near the support. Derivatives of these local coordinate
maps are uniformly bounded there. Differentiating the phases in \eqref{eq:16}
costs $O(T)$ and differentiating the bump costs $O(q)$, also with
rescaled coefficient derivatives. This gives $O_*(T)$.
For $i<n$, conjugating $E_{in}$ by $[\mathbf a b]$ gives last
column $\mathbf a b e_i^t$ above the diagonal. Only its last entry
contributes to the character, so $D_{in}$ acts there by
$\sigma\lambda b_{ri}$. The bound for $D_{nn}$ follows from $C_1$. This proves the remaining assertion in \eqref{eq:17}.

\section{A positive local integral and its separation}\label{sec:6}

Use nonnegative nonzero smooth bumps $a_0$ supported in $(1,2)$
and $f_0$ supported in $(-1,1)^r$. At $x=z(\xi,1)$ with $z>0$ take
\begin{equation}
\Phi_\infty^0(x)=q^{r/2}a_0(z)\omega_\infty(z)^{-1}f_0(q\xi),
\tag{23}\label{eq:23}
\end{equation}
extended by zero. In \eqref{eq:4}, for each summand take $x$ to be the
real component of the Schwartz argument and replace both cusp
factors by $\phi_i(gk(\xi)^{-1})$ at infinity. Denote this coupled
period by $P_*(s)$. It descends because a central rescaling is
absorbed by the scalar integration, preserving the Schwartz argument.
It will be written as a sum of ordinary periods below.

On unfolding, $x=eg_\infty$ and the translations cancel $k(\xi)$
in \eqref{eq:7}. The central characters cancel $\omega_\infty(z)^{-1}$,
the determinant twist cancels the full first determinant phase in
\eqref{eq:16}, and the opposite Whittaker characters cancel. Thus the real
factor is entire and has the \emph{exact} value
\begin{equation}
\begin{aligned}
  Z_{\infty,*}(1/2)&=b_\infty q^{-r/2}
   \left(\int a_0(z)z^{n/2}\,d^\times z\right)
   \left(\int f_0(y)\,dy\right)\\
   &\quad{}\times\int_{N_r\backslash H}|W_2([h])|^2|\det h|^{-1/2}\,dh\\
   &\asymp q^{-(n^2-1)/2}.
\end{aligned}
\tag{24}\label{eq:24}
\end{equation}
Indeed $|\det h|\asymp T^N$ on this support and the norm is one.
More generally, replace $z^{n/2}$ by $z^{ns}$ and
$|\det h|^{-1/2}$ by $|\det h|^{s-1}$ in \eqref{eq:24} for $Z_{\infty,*}(s)$.
With fixed measure constants absorbed, the finite combinations
of \S\ref{sec:2} give
\begin{equation}
\sum_{\rho} b_\rho(s+it) P_{*,\rho}(s)
 = Z_{\infty,*}(s) L_f(s+it,\Pi_1\times\Pi_2).
\tag{24a}\label{eq:24a}
\end{equation}
Here $\rho$ indexes the fixed finite data, and $b_\rho$ is a product
of Laurent polynomials in the variables $\ell^{-(s+it)}$. In particular
the extraction never divides by an archimedean $L$-factor.

\paragraph{Separation of the period.}
Positivity in \eqref{eq:24} concerns the recombined integral. Having
extracted the finite function in \eqref{eq:24a}, we now expand each
coupled period in ordinary periods. Let $\beta$ be a smooth cutoff equal to one on
the support of $f_0$, supported in $(-2,2)^r$, and set
$w_1=w$, $w_2=0$. On a torus of side 4 expand
\begin{equation}
\beta(y)e^{iqw_i\cdot y}\phi_i(g k(y/q)^{-1})
    =\sum_{\nu\in\mathbb Z^r}\phi_{i,\nu}(g)e^{2\pi i\nu\cdot y/4}.
\tag{25}\label{eq:25}
\end{equation}
The resulting ordinary periods, indexed by $\nu,\mu$, have real data
\begin{equation}
\Phi_\infty(x)=q^{r/2}a_0(z)\omega_\infty(z)^{-1}
 e^{-iT w\cdot\xi}F(q\xi),\qquad
 F(y)=f_0(y)e^{2\pi i(\nu+\mu)\cdot y/4}.
\tag{26}\label{eq:26}
\end{equation}
Write $\langle\nu\rangle=1+\|\nu\|$. For any fixed word $D$ of
length $j$ in matrix derivatives and word $X$ in the $X_l$,
including empty words, and any $A_1>0$,
\begin{equation}
\|D\phi_{1,\nu}\|_2\ll T^j\langle\nu\rangle^{-A_1},\qquad
 \|D X\phi_{2,\mu}\|_2\ll T^j\langle\mu\rangle^{-A_1}.
\tag{27}\label{eq:27}
\end{equation}
In the defining Fourier coefficient of the vector, first integrate
by parts $A_1$ times in a coordinate of $y$ of largest frequency,
taking $A_1$ integral by rounding up and treating zero frequency
directly. Do this \emph{before} applying $D$ or $DX$. There are no
boundary terms. The row translations commute. Each derivative
hitting the modulated translated vector inserts
$-(V_a-\lambda(w_i)_a)/q$ on the original vector. Derivatives of the
cutoff are fixed and these centered operators preserve bounded
families by \eqref{eq:17}. Now pass $D$ or $DX$ through the translation
in the integral. The adjoint changes $X_l$ by a combination of the
$V_j$ with coefficients $O(1/q)$, since
$[E_{na},\theta^l]$ belongs to the abelian bottom row ideal of the
strictly lower algebra. On the second family all such moved $X_l$
therefore cost $O_*(1)$. General derivatives become bounded
combinations of matrix derivatives. Unitarity, \eqref{eq:8} and \eqref{eq:17} prove
\eqref{eq:27} with constants depending only on the words, decay order and
fixed data.

For fixed $T$ this series converges rapidly in the smooth topology.
In a right half-plane unfold termwise and resum by \eqref{eq:25}. The required
absolute convergence follows also from the positive unfolding of \S\ref{sec:2}
with a common fixed Schwartz majorant for \eqref{eq:26} at fixed $T$ and the
rapid smooth decay of the coefficients. At the real place one can
use \eqref{eq:6} and continuity on that half-plane, or Cauchy--Schwarz with the
local positive integral of \S\ref{sec:3}. The test and translations depend on
the last row, unchanged by the left unipotents of the unfolding.
This verifies the coupled calculation \eqref{eq:24}. Formula \eqref{eq:5} continues
the sum locally normally off the elementary poles, since Schwartz
seminorms of \eqref{eq:26} grow only polynomially in
$1+\|\nu\|+\|\mu\|$ and the cusp forms satisfy \eqref{eq:27}. All identities
at $1/2$ follow by continuation. For a bounded given $t$ the same
calculation with $T=\max(1,|t|)$ and $c=t/T$ still gives a nonzero
factor \eqref{eq:24} and holomorphic periods near $1/2$. This in particular
gives regularity of the finite function there, then boundedness on
compact parts of the line. Only $|c|=1$ is used for the large aspect
estimates below.

Consider the real centralizer subgroup
\begin{equation}
h(u)=I+\sum_{l=1}^r u_l\theta^l,\qquad
 \Omega=\{h(u):\|u\|_\infty\le1\},\qquad
 \Omega'=\{h(u):\|u\|_\infty\le2\}.
\tag{28}\label{eq:28}
\end{equation}
Every endomorphism commuting with $\theta$ is a polynomial in it
by cyclicity of the first column. The displayed subgroup is abelian,
and triangularity of multiplication gives Haar measure $\prod_l du_l$.
Its commuting invariant fields, corresponding to $X_l$, are
$\partial_l+\sum_{j=1}^{r-l}u_j\partial_{j+l}$. They form a frame
with smoothly bounded inverse on $\Omega'$. Sobolev embedding of
order $s_n=\lfloor r/2\rfloor+1>r/2$, with a cutoff inside the
larger box, bounds $\sup_{h\in\Omega}|\phi_{2,\mu}(gh)|^2$ by
a constant times the sum over words $|X|\le s_n$ of
$\int_{\Omega'}|X\phi_{2,\mu}(gh)|^2\,dh$.
Using right invariance, height comparability, \eqref{eq:12} and \eqref{eq:27} gives
\begin{equation}
\int_{[G]}\mathcal H^{1+\epsilon}
       \sup_{h\in\Omega}|\phi_{2,\mu}(gh)|^2\,dg
 \ll_{\epsilon,A_1}q^{2N\epsilon}\langle\mu\rangle^{-A_1}.
\tag{29}\label{eq:29}
\end{equation}
This integrated supremum controls the moving cusp form. It remains
to estimate the mean square of the Eisenstein series over $\Omega$.

\section{The Fourier transform and the two real sums}\label{sec:7}

Estimate $E_\Phi(gh,1/2)$ for \eqref{eq:26}, $h\in\Omega$. In \S\S\ref{sec:7}--\ref{sec:9} we suppress
fixed powers of $1+\|\nu\|+\|\mu\|$. Only finitely many seminorms
are used at any fixed decay order. Split \eqref{eq:5} at $a_*=1/q$.
On positive real scalars let
$(\omega_{\Pi_1}\omega_{\Pi_2})_\infty(z)=z^{i\gamma}$.
Here $\Phi(0)=0$ and $\widehat\Phi(0)\ll_A q^{-A}$ for all $A$
by integrating against $z^{-nit}$ in the radial variable. Its
continued multiplier in \eqref{eq:5} has magnitude $O(q^{n/2})$ at the center.

Put $y'=(y_1,\ldots,y_r)$, $\alpha=w/(nc)$. In the dual integral
replace the original positive real scalar by $T$ times a new one,
so the lower endpoint is again $1/q$. We claim
\begin{equation}
\begin{aligned}
  \widehat\Phi_\infty(T y)&=q^{-(n+1)/2} e^{-nit\log z_0}
    A_q\big(y_n,q(y'/y_n-\alpha)\big)\\
   &\quad{}+ O_L(q^{-L}(1+\|y\|)^{-L}),\qquad z_0=\frac{nc}{2\pi y_n}.
\end{aligned}
\tag{30}\label{eq:30}
\end{equation}
The first term is zero off a fixed compact chart with $cy_n$
bounded below by a positive constant. In these coordinates $A_q$
is uniformly smooth in the first variable and uniformly Schwartz
in the second, also after any fixed derivatives.

Indeed by integration in $q\xi$ the transform is
\begin{equation}
q^{-r/2}\int a_0(z)z^{r-i\gamma}
  e^{iT(2\pi z y_n-nc\log z)}
  \mathcal F_+F\big(q(2\pi z y'-w)\big)\,dz,
\tag{31}\label{eq:31}
\end{equation}
where $\mathcal F_+F(\eta)=\int F(x)e^{ix\cdot\eta}\,dx$.
Cut off smoothly to a fixed compact neighborhood of the projection
of $2\pi z y'=w,\ 2\pi z y_n=nc$ for $z\in\operatorname{supp}a_0$.
Off it on bounded sets, partition according to which equality fails
by a fixed amount. Use Fourier decay in the first case and integration
by parts in $z$ in the second, gaining $T^{-1}$ at a cost at most
$O(q)$ per amplitude derivative. Large $\|y'\|$ alone gives arbitrary
decay in $q\|y'\|$. For large $|y_n|$ alone each integration by parts
gains $(T|y_n|)^{-1}$ at a cost $O(q(1+\|y'\|))$. When both are
large, denote the requested decay order temporarily by $L$.
Use $K=L$ integrations and Fourier decay order $M=2L$ on the
differentiated amplitudes.
The bound apart from the prefactor is
\[
(T|y_n|)^{-K}(q\|y'\|)^K(q\|y'\|)^{-M}.
\]
Thus $K=L,M=2L$ suffices simultaneously. For derivatives
of the remainder first raise the requested order to absorb the fixed
polynomial losses from differentiating.

On the chart set $\eta=q(y'/y_n-\alpha)$ and $z=z_0(1+s'/q)$.
The Fourier argument becomes $w s'+nc(1+s'/q)\eta$. Removing the
phase of \eqref{eq:30} and a constant phase leaves
$ncT(s'/q-\log(1+s'/q))$.
The quantity $1+s'/q$ stays in a compact subinterval of $(0,\infty)$.
The first derivative has magnitude comparable to $|s'|$ and all
higher derivatives are bounded. For $|s'|\le c_0\|\eta\|$ with
small $c_0>0$ the Fourier argument has size $\gg\|\eta\|$.
For $|s'|\gg\|\eta\|$ and $|s'|\ge1$, integrate by parts repeatedly
with this phase, using a smooth partition on dyadic $|s'|$ intervals.
Each integration earns a factor $O(|s'|^{-1})$ since $\eta/q$ is
bounded and all amplitude derivatives in $s'$ are bounded. The
same holds after $y_n,\eta$ derivatives taken in the new coordinates,
as the remaining phase is independent of them. Integration gives
arbitrary decay in $\eta$, with the bounded region treated directly.
The chart integral defines $A_q$ exactly, absorbing $z_0$ from
$dz=z_0\,ds'/q$ and the constant phase.

Fix the finite units in \eqref{eq:4} and \eqref{eq:5} until the end. The finite test
functions give rows $x/D_0$ with $x\in\mathbb Z^n$, a fixed denominator
$D_0$ and bounded coefficients $b(x)$ periodic modulo a fixed integer
$M$. This follows from compact support and local constancy, uniformly
under the finite maximal compacts. Write
\[
(J,L_h,\beta_0)=
 \begin{cases}
 (G_0,x\mapsto xh,0)&\text{direct},\\
 (G_0^{-t},x\mapsto xh^{-t},\alpha)&\text{dual}.
 \end{cases}
\]
\paragraph{Overlapping shells.}
We partition the norm $\|xJ\|$ before applying the moving chart.
Use the scales $R_j=2^{j/2}$, $j\in\mathbb Z$. Choose a nonnegative
$\vartheta\in C_c^\infty((0,1))$ positive on $[1/5,4/5]$.
For $x\ne0$ set $u=\log_2\|xJ\|$ and
$S(u)=\sum_{\ell\in\mathbb Z}\vartheta(u-\ell/2)$.
The interval of positivity has length greater than $1/2$, so the
smooth $1/2$-periodic function $S$ is bounded away from zero.
The cutoffs $\vartheta(u-j/2)/S(u)$ sum to one, with at most two
nonzero at any point. Each is supported in $R_j<\|xJ\|<2R_j$,
and its derivatives of order $k$ in $xJ$ are $O_k(R_j^{-k})$ by
rescaling.

For $R=R_j$ put $y=L_h(xJ)$. The main sums, with fixed constants
absorbed, are
\begin{equation}
q^{r/2}R^{-n/2}\sum_{x\ne0} b(x)e^{iT f_*(y)}
 W_{R,q}\left(xJ/R,y_n/R,q(y'/y_n-\beta_0)\right),
\tag{32}\label{eq:32}
\end{equation}
where
\begin{equation}
f_{\mathrm{dir}}(y)=-nc\log|y_n|-w\cdot y'/y_n,\qquad
 f_{\mathrm{dual}}(y)=nc\log|y_n|.
\tag{33}\label{eq:33}
\end{equation}
The direct scalar character cancels its counterpart in \eqref{eq:26}.
In \eqref{eq:30} for scalar $\rho$ substitute $z_0=ncD_0/(2\pi\rho y_n)$
against the inverse scalar character. The dual prefactor is
$T^{n/2}q^{-(n+1)/2}=q^{r/2}$. In both integrals put $u=\rho R$.
For $Y=y_n/R$, $\eta=q(y'/y_n-\beta_0)$, the weights apart from
the shell cutoff and constants of bounded modulus are
\begin{equation}
\begin{aligned}
 &Y^{-i\gamma}F(\eta)\int_{R/q}^\infty
      a_0(uY/D_0)u^{n/2}\,d^\times u &&(Y>0),\\
 &\int_{R/q}^\infty A_q(uY/D_0,\eta)u^{n/2-i\gamma}\,d^\times u
      &&(cY>0).
 \end{aligned}
\tag{33a}\label{eq:33a}
\end{equation}
On either support $|Y|\asymp1$, $u\asymp1$, $R\ll q$ by the
compact chart, bounded distortion and radial cutoff. Insert smooth
cutoffs to these $Y$ charts. The integration endpoint is independent
of the row variables. Thus the weights have bounded derivatives in
the first two variables and are Schwartz with derivatives in the last.

Smoothly cut the last variable to size $O(\Delta)$, so
\begin{equation}
\|y'-\beta_0 y_n\|\ll R\Delta/q .
\tag{34}\label{eq:34}
\end{equation}
The errors from \eqref{eq:30} and this truncation on any shell are bounded
for arbitrary $L$ by
\begin{equation}
O_L\big(q^{-L}R^{-n/2}(1+R/q)^{-2n} N(R)\big).
\tag{35}\label{eq:35}
\end{equation}
For \eqref{eq:30} integrate with $u=\rho R$, taking enough decay to absorb
$T^{n/2}$. For \eqref{eq:34} choose the Schwartz order large compared with
$L/\log_q\Delta$. On occupied shells
$R^{-n/2}N(R)\ll K_0^{n/2}+R^{n/2}$.
Indeed for $i\le n/2$ use $R\gg K_0^{-1}$ and for $i>n/2$
majorize $R^{i-n/2}K_0^{n-i}$ by $\max(R,K_0)^{n/2}$.
There are $O(1+\log q+\log\mathcal H)$ occupied scales below a fixed
multiple of $q$ and the tail of \eqref{eq:35} is summable. This controls
the errors uniformly in the cusp.

\section{The two centralizer charts and exceptional directions}\label{sec:8}

For $x\ne0$ real and $0<\rho<1$,
\begin{equation}
\operatorname{vol}\{h\in\Omega:
 \|L_h(x)'-\beta_0 L_h(x)_n\|\le\rho\|x\|\}\ll \rho^r .
\tag{36}\label{eq:36}
\end{equation}
To see this, set $u_0=t_0=1$ and
$t_j=-u_j-\sum_{i=1}^{j-1}u_i t_{j-i}$, so $h^{-1}=\sum_{j=0}^r
t_j\theta^j$. The central lines in the original coordinates have
generators
\begin{equation}
(eh^{-1})_{n-j}=t_j\quad(0\le j\le r),\qquad
 (v^t h^t)_j=\sum_{i=1}^j v_i u_{j-i}\quad(1\le j\le n).
\tag{37}\label{eq:37}
\end{equation}
Normalize respectively by the last and first coordinates. In the
displayed order of the free coordinates the Jacobians are $(-1)^r$
and $1$. Before normalization the second is $v_1^r$.
Both inverses are triangular polynomials, with integral coefficients
for the first and coefficients in the ring generated by $v_i,v_1^{-1}$
for the second. By bounded distortion, after unit normalization
a row in \eqref{eq:36} is within $O(\rho)$ of one sign of the corresponding
unit generator. For small $\rho$ the normalizing coordinate stays
bounded away from zero. In the polynomial inverse chart this forces
$u$ into a ball of radius $O(\rho)$, proving \eqref{eq:36}. Larger $\rho$
are harmless. The same triangular maps are bijections over any
residue ring where $v_1$ is a unit.

Let $N_h$ count rows on the shell satisfying \eqref{eq:34}, allowing fixed
enlargements. Its supremum is $O(N_{\Delta/q}(R))$ by \eqref{eq:13}, and its
integral over $\Omega$ is $O((\Delta/q)^r N(R))$ by \eqref{eq:36}. The squared
$L^2(\Omega)$ norm of \eqref{eq:32}, even with absolute values inside, is
\begin{equation}
\ll q^r R^{-n}\sup_h N_h\int_\Omega N_h\,dh
 \ll \Delta^{2r} R^{-n}N_{1/q}(R)N(R).
\tag{38}\label{eq:38}
\end{equation}
By \eqref{eq:14} this is $\ll\Delta^{2r} q^{1-a}\mathcal H$ except possibly for
\begin{equation}
q^{1-a}\le R\ll q,\qquad K_0\le q^a.
\tag{39}\label{eq:39}
\end{equation}
Thus only in \eqref{eq:39} do we need cancellation. Minkowski's theorem
applied to the unimodular image in
coordinates $(y'-\beta_0 y_n,y_n)$ gives a nonzero $d_0\in\Lambda_J$
for every $h$, with $z=L_h(d_0)$ satisfying
\begin{equation}
|z_n|\le C q^{1-1/n},\qquad
           \|z'-\beta_0 z_n\|\le C q^{-1/n}.
\tag{40}\label{eq:40}
\end{equation}
The box volume is an arbitrarily large constant on increasing $C$.
Discard $h$ for which any such vector has
$|z_n|<q^{1-1/n-\tau_*}$. For dyadic lengths $D$ of $d_0$ between
$1/K_0$ and $O(q^{1-1/n-\tau_*})$ there are $O((K_0D)^n)$ choices
by packing. Each costs $O(q^{-r/n}D^{-r})$ by \eqref{eq:36}, with the trivial
bound if necessary. Summing the resulting geometric series gives
exceptional measure $\ll K_0^n q^{-\tau_*}$. In \eqref{eq:39} we have
$N_h\ll\Delta^r q K_0^{b_0}$. The exceptional contribution to the
squared integral is therefore
\begin{equation}
\ll \Delta^{2r} q^{r-n(1-a)+2-\tau_*}K_0^{n+2b_0}
 \le \Delta^{2r}q^{1+3na-\tau_*}\le \Delta^{2r}q^{1-2a}.
\tag{41}\label{eq:41}
\end{equation}

\section{Cancellation of order \texorpdfstring{$2n+1$}{2n+1} on real segments}\label{sec:9}

On the complement choose \eqref{eq:40} with $|z_n|\ge q^{1-1/n-\tau_*}$.
Split the lattice into cosets of $\mathbb Z M d_0$ with $M$ the
period in \eqref{eq:32}. Partition the integer coordinate on each coset into
blocks of
\begin{equation}
X=\lfloor c_1 R/q^{1-1/n}\rfloor\gg q^{1/n-a}
\tag{42}\label{eq:42}
\end{equation}
entries. Take $c_1>0$ sufficiently small in terms of the fixed
constants. Every block meeting the support stays, including its
real segment, in an enlarged shell and cone with $|y_n|\asymp R$
of constant sign. The longitudinal and transverse displacements
are $O(c_1R)$ and $O(c_1 R/q)$ by \eqref{eq:40}. The coefficient $b(x)$
is constant and the total number of entries in retained blocks
is at most the enlarged count $N_h$.

We need a derivative small compared with one but large enough for
the second derivative test after differencing. At $R\asymp q$ and
$|z_n|\asymp q^{1-1/n}$ the logarithmic term at order $2n$ still has
size comparable to one. On $y(j)=y(0)+j Mz$ the derivative of
order $d=2n+1$ of $T f_*(y(j))/(2\pi)$ has constant sign and
magnitude comparable to
\begin{equation}
\lambda_d=T(M|z_n|/R)^d,\qquad
 q^{-1/n-d\tau_*}\ll\lambda_d\ll q^{-1/n+da}.
\tag{43}\label{eq:43}
\end{equation}
Indeed the logarithmic derivative of order $d$ is
$(-1)^{d-1}(d-1)!(Mz_n/y_n)^d$ before its constant multiplier.
The identity
\[
\frac{y(j)'}{y_n(j)}-\frac{z'}{z_n}
 =\frac{y(0)'-(z'/z_n)y_n(0)}{y_n(j)}
\]
makes the derivative of order $d$ of the ratio at most
$d! |Mz_n/y_n|^d \|y'/y_n-z'/z_n\|$ in norm. The last norm is
$O(\Delta/q+q^{-1+\tau_*})=o(1)$ by \eqref{eq:34} and \eqref{eq:40}. Since $|nc|=n$,
the rational term cannot cancel the logarithmic one.

For a sum $S$ of unimodular terms on a subinterval of a block
extend by zero. For integers $1\le H\le X$ average $H$ consecutive
shifts, apply Cauchy--Schwarz on the outer support of length at most
$2X$, and expand the square. The diagonal contributes at most $HX$
before the factor $2X/H^2$, and grouping the other terms by shift
differences gives
\begin{equation}
(|S|/X)^2\ll H^{-1}+\max_{1\le h\le H}|S_h|/X .
\tag{44}\label{eq:44}
\end{equation}
Here $S_h$ is the sum with phase difference at $h$ on the interval
of common support. Take $d-2=2n-1$ differences with
$H_i=\lfloor q^{\gamma_i}\rfloor$, $\gamma_i=2^{i-1}/(2nJ_0)$,
$1\le i\le d-2$. Each is at most $X$ since
$\sum_i\gamma_i<1/(4n)$. The second derivative of each surviving
phase in cycles has constant sign and size comparable to
$D_2=\lambda_d h_1\cdots h_{d-2}$ by integrating the derivative in
\eqref{eq:43} over the shift box. Its arguments are all in the original segment.

Here is the needed second derivative estimate. If $|g''|\asymp D_2$
on an interval of length at most $X$, the sum of $e^{2\pi i g(j)}$
is $O(X\sqrt{D_2}+1/\sqrt{D_2})$. For $D_2$ bounded below this is
trivial. Otherwise remove the intervals where the monotone $g'$
is within $\sqrt{D_2}$ of an integer. There are $O(1+XD_2)$ of
length $O(1/\sqrt{D_2})$. On each complementary interval drop at
most two endpoints. The increments $g(j+1)-g(j)$ are monotone and
lie between two successive integers at distance $\ge\sqrt{D_2}$
from both. Telescope the differences of successive exponentials
using the reciprocal of $e^{2\pi i(g(j+1)-g(j))}-1$. Its supremum
and total variation are $O(1/\sqrt{D_2})$, the latter by integration
of the absolute derivative on that range of increments. Summing
over the intervals proves the assertion.

Dividing the resulting bound by $X$ gives
\begin{equation}
\ll q^{(-1/n+da+1/(4n))/2}
       +q^{-1/n+a+(1/n+d\tau_*)/2}\ll q^{-1/(4n)}.
\tag{45}\label{eq:45}
\end{equation}
Here $d\tau_*=1/(8n)$. On iteration back in \eqref{eq:44} the shift terms
save $\gamma_i/2^i=1/(4nJ_0)$ and the final term saves
$1/(4n\,2^{d-2})=1/(2nJ_0)$. Thus each subinterval sum is
$O(Xq^{-8a})$.

The angular variable in \eqref{eq:32} has total variation
$\ll qXM(q^{-1/n}+|z_n|\Delta/q)/R\ll\Delta$ on a block, by
differentiating the quotient. The other two variables have bounded
variation, and the angular cutoff is at scale $\Delta$. Partial
summation gives $O(X\Delta q^{-8a})$ per block. Charging entries
to the enlarged count and applying \eqref{eq:38} gives a squared integral
on the good set
\begin{equation}
\ll\Delta^{2r+2}q^{1-16a}\mathcal H .
\tag{46}\label{eq:46}
\end{equation}
The pointwise bound uses only $N_h$, so no measurable choice of
short vector is required.

\section{The real bound}\label{sec:10}

Since $\Delta^{2r+2}=q^{a/4}$, the bounds \eqref{eq:38} outside \eqref{eq:39}, \eqref{eq:41}
and \eqref{eq:46} all save at least $a/2$ over $q\mathcal H$. Sum the shells
in $L^2(\Omega)$, use \eqref{eq:35} and integrate over finite units by the
triangle inequality. For some fixed $B$,
\begin{equation}
\int_\Omega |E_\Phi(gh,1/2)|^2\,dh
 \ll (1+\|\nu\|+\|\mu\|)^B q^{1-a/2}
          \mathcal H(1+\log q+\log\mathcal H)^2 .
\tag{47}\label{eq:47}
\end{equation}
For a separated period apply Cauchy--Schwarz, taking the first
cusp form out by \eqref{eq:27}. In the remaining integral of
$|\phi_{2,\mu}|^2 |E_\Phi|^2$ insert the normalized average of
$g\mapsto gh$ by right invariance. Use the supremum for the cusp
form, \eqref{eq:47} for the series, and then \eqref{eq:29} since
$(1+\log\mathcal H)^2\ll_\epsilon\mathcal H^\epsilon$.
The square roots sum absolutely over $\nu,\mu$ by choosing $A_1$
large compared with $B$ and $n$. For each fixed finite choice
\begin{equation}
|P_*(1/2)|\ll_\epsilon q^{(1-a/2)/2+N\epsilon}(1+\log q).
\tag{48}\label{eq:48}
\end{equation}
Take $\epsilon=a/(32N)$ and $1+\log q\ll_a q^{a/32}$. By \eqref{eq:24}
and \eqref{eq:24a} the exponent of $q$ in the bound for the finite function
is at most
\[
(n^2-1)/2+(1-a/2)/2+a/16=n^2/2-3a/16<n^2/2-2\delta_n .
\]
Since $T=q^2$ this proves \eqref{eq:1}, with the compact range covered in \S\ref{sec:6}.
\qed

\section{The local calculation at a fixed prime}\label{sec:11}

We now keep the real data fixed up to parity. At $p$ the centralizer
still moves the row direction, but we can make the second vector
transform by a character. The question at odd depth is whether the
first restriction can then be chosen to match it.

Let $F=\mathbb Q_p$, $\mathfrak o=\mathbb Z_p$, $K_j=\mathrm{GL}_j(\mathfrak o)$,
$K_j(s)=1+sM_j(\mathfrak o)$ for $s$ a positive power of $p$.
Put $K=K_n$ and
\[
Q=p^{2m+\iota}=Dq^2,\qquad D=p^\iota,\qquad q=p^m,\qquad
 s_1=Dq,\qquad \iota\in\{0,1\}.
\]
Thus $Q=qs_1$ and $D\in\{1,p\}$ is bounded for fixed $p$.
In \S\S\ref{sec:11}--\ref{sec:14} take $m$ sufficiently large. We distinguish two units
$c,c_{\log}\in\mathfrak o^\times$ by
\begin{equation}
\begin{aligned}
 \chi_p(1+y)&=\psi_p(Q^{-1}c y) && (y\in s_1\mathfrak o),\\
 \chi_p(1+y)&=\psi_p(Q^{-1}c_{\log}\log(1+y))
                                      &&(y\in p^2\mathfrak o).
 \end{aligned}
\tag{49}\label{eq:49}
\end{equation}
The first law follows from additivity modulo $Q$, the second from
the logarithm isomorphism on $1+p^2\mathfrak o$ (the convergent log
and exponential series are inverse there and preserve valuation).
Both parameters are units by testing $1+p^{2m+\iota-1}\mathfrak o$.
We make no identification of their lifts, even modulo $q$.

Use \eqref{eq:15} with the first $c$. At infinity for large $|t|$ we had
$v_1=\pm1$. Here $v_1=(-1)^{n-1}c^n$ is an arbitrary such unit,
possibly different from both signs. The normalized chart in \eqref{eq:37}
still has determinant one even if $p\mid n$. On $K_n(s_1)$ write
$\xi_B(1+X)=\psi_p(Q^{-1}\operatorname{tr}(BX))$ for integral $B$.
It is a character trivial on $K_n(Q)$ since $Q\mid s_1^2$.
The columns $(A-cI)^j e_1^t$, $0\le j<n$, where $e_1$ is the
first basis row, give a unimodular basis by triangularity. In this
basis $A-cI$ is $\theta$, since $(A-cI)^n=0$.

Set $\mathbf a=\operatorname{diag}(Q^{j-n})_{1\le j<n}$,
in particular $\operatorname{diag}(q^{-2r},\ldots,q^{-2})$ in even
depth. For each left sign $\sigma$ a nonzero Whittaker vector with
right character $\xi_{\sigma\theta}$ exists. Take a fixed vector
$W^0$ with $W^0(1)=1$, fixed by $K_n(s_1)$ for large $m$. Right
translate by $[\mathbf a]^{-1}$ and project onto $\xi_{\sigma\theta}$
by averaging right translations against the conjugate character.
Its value at $[\mathbf a]$ is one. Indeed $k\in K_n(s_1)$ factors
as $u b$ with $u$ upper unitriangular and $b$ lower triangular,
both congruent to $1$ modulo $s_1$, by elimination with unit pivots.
The strict upper entries of $k$ agree with those of $u$ modulo $Q$.
Conjugation by $[\mathbf a]$ contracts the strict lower entries
and scales the simple upper entries by $Q^{-1}$. Hence
$W^0([\mathbf a]k[\mathbf a]^{-1})=\xi_{\sigma\theta}(k)$.
For the first representation translate by the change-of-basis
matrix above, giving character $\xi_{A-cI}$. Twisting the function by
$\chi_p(\det g)$ gives character $\xi_A$ by \eqref{eq:49} and
$\det(1+X)\equiv1+\operatorname{tr}X\bmod Q$. For the
conjugation used here, right translation by $k$ changes the
character matrix from $B$ to $kBk^{-1}$, since the character is
then evaluated on $k^{-1}(1+X)k$.

\subsection{Support and the dimension bound}

Consider the full right character spaces for $W_1^\chi(g)=
\chi_p(\det g)W_1(g)$ and $W_2(g)$, with signs and matrices
$(\sigma,B)=(1,A),(-1,\theta)$, so the right character is
$\xi_{\sigma B}$. In either case the restriction to $H$ is supported on
\begin{equation}
N_r(F)\mathbf a K_r(q).
\tag{50}\label{eq:50}
\end{equation}
Indeed, for $W([\mathbf a]g)$ the simple left characters have
parameter $\sigma Q^{-1}$. In the embedded $H$, modulo left $N_r$,
write $g=l[k]$ with $l=\operatorname{diag}(p^{l_1},\ldots,p^{l_r},1)$,
$l_n=0$, $k\in K_r$. Insert $1+yE_{ib}$, $i<b\le n$, between
$l$ and $[k]$, for $y\in s_1\mathfrak o$. On the right the coefficient
of $\sigma y/Q$ is $([k]B[k]^{-1})_{bi}$, on the left it is
$\mathbf1_{b=i+1}p^{l_i-l_b}$. Nonvanishing requires the characters
to agree for every $y$. Taking $y\in Q\mathfrak o$ first gives
$l_i\ge l_{i+1}$.

If precisely the first $j>0$ valuations are positive, the lower left
$(n-j)$ by $j$ block of $[k]B[k]^{-1}$ contains a unit. Otherwise
modulo $p$ the span of the first $j$ columns of $[k]^{-1}$ would be
a nonzero $B$-invariant space in $\ker e$. This is impossible since
$e,eB,\ldots,eB^{n-1}$ form a basis even modulo $p$. In $eB^a$
the first nonzero entry is a one in column $n-a$ by the subdiagonal
ones. Test the unit entry with $y=Q/p$. The right character is
nontrivial and the left trivial, a contradiction. Hence $l=1$.

The remaining tests say that the strict lower triangle of
$[k]B[k]^{-1}$ equals that of $\theta$ modulo $q$. Write $M$ for
this conjugate. Over $\mathfrak o/q\mathfrak o$ the rows $eM^a$
have the same leading positions and ones as $eB^a$. But
$eM^a=eB^a[k]^{-1}$, so by stacking these rows in reverse order
we see $[k]^{-1}$ is the quotient of two upper unitriangular
matrices. Lifting the upper unipotent part and using that
$\mathbf a$ normalizes $N_r$ proves \eqref{eq:50}.

By injectivity in \eqref{eq:8} the dimension of each character space is at
most $D^N$. Indeed restrictions on \eqref{eq:50} are determined by their
values on representatives for
\[
(N_r(F)\cap K_r(q))\backslash K_r(q)/K_r(s_1).
\]
The left and right characters agree on the overlap, using the
simple scaling by $Q^{-1}$ and the upper-left block $\theta_r$ of
both matrices. For $D=1$ there is one representative. For $D=p$
the quotient on the right before taking left orbits is the additive
matrix space $M_r(\mathbb F_p)$, and dividing by strictly upper
matrices leaves $p^{r(r+1)/2}$ representatives. This proves
one-dimensionality for even depth, including $p=2$. In particular
the $\xi_{-\theta}$ space in the second representation is a line
in even depth.

\subsection{Dimension at odd depth}

Suppose $D=p$. The $p^{r(r+1)/2}=p^N$ representatives give an
upper bound for the dimension of each character space. To obtain
the reverse bound we construct $p^{2N}$ orthogonal endomorphisms
of each space. The action of $K_n(q)$ preserves either character
space $V$, since commutators with
$K_n(s_1)$ lie in $K_n(Q)$. Consider the space $\mathfrak p$ of
matrices over $\mathbb F_p$ with last row zero. For each $X\in
\mathfrak p$ choose an integral lift with last row zero, writing
$U_X$ for the unitary action of $1+qX$ on $V$. The group commutator
in the order $g_Xg_Yg_X^{-1}g_Y^{-1}$, $g_X=1+qX$, is
$1+q^2[X,Y]\bmod Q$, since $q^3$ is divisible by $Q$.
It lies in $K_n(s_1)$. Thus
\begin{equation}
U_X U_Y U_X^{-1} U_Y^{-1}
     =\psi_p\big(\sigma p^{-1}\operatorname{tr}(\theta[X,Y])\big) I_V .
\tag{50a}\label{eq:50a}
\end{equation}
Here $\operatorname{tr}(ve[X,Y])=0$ because the bracket has last
row zero. This alternating pairing is nondegenerate over every
$\mathbb F_p$. If it vanishes against all $Y$, then
$\operatorname{tr}([\theta,X]Y)=0$ for all such $Y$, so the first
$r$ columns of $[\theta,X]$ vanish. Column $j+1$ of $X$ is therefore
$\theta$ times column $j$ for all $j\le r$. Its first column
determines $X$ as a polynomial in $\theta$. The last row is zero,
forcing this polynomial of degree $<n$ to vanish.

Consequently $U_X$ for the $p^{nr}$ different $X$ are nonzero
pairwise orthogonal elements of $\operatorname{End}(V)$ for the
Hilbert--Schmidt inner product. For $X\ne X'$ conjugate
$U_X^* U_{X'}$ by a $U_Y$ giving a nontrivial scalar in \eqref{eq:50a} for
their difference. The trace must be zero. Thus
$(\dim V)^2\ge p^{nr}=p^{2N}$. Together with the upper bound, evaluation
at the representatives is an isomorphism onto all $p^N$ coordinates.
This argument uses no division by two or choice of a square root of
a character.

\paragraph{Matching the restrictions.}
In either parity the compact abelian group
\[
C=\{h(u)\text{ of \eqref{eq:28}}:u\in\mathfrak o^r\}
\]
centralizes $\theta$ and normalizes $K_n(s_1)$. Take a simultaneous
unit eigenvector $W_2$ for its action on the second space, possible
by finite-dimensional unitarity. Hence for the corresponding cusp form
\begin{equation}
|\phi_2(gh)|=|\phi_2(g)|\quad(h\in C).
\tag{51}\label{eq:51}
\end{equation}
Haar probability is product measure in $u$. Choose $W_1^\chi$ with
values conjugate to $W_2$ on the representatives above. On all of
$H$ the restrictions are conjugate by \eqref{eq:50}, opposite left characters
and opposite right characters on $K_r(s_1)$. Untwisting gives $W_1$
of norm one by \eqref{eq:8}, since the twist is unitary.

\subsection{The local zeta integral}

Write $\omega_p=\omega_{\Pi_1,p}\omega_{\Pi_2,p}\chi_p^n$.
Take
\begin{equation}
\Phi_p(x)=q^{r/2}\mathbf1_{\{x'\in s_1\mathfrak o^r,\ x_n\in\mathfrak o^\times\}}
      \omega_p(x_n)^{-1}\psi_p(-Q^{-1}w\cdot x'/x_n).
\tag{52}\label{eq:52}
\end{equation}
In \eqref{eq:7} the right translation by $k(\xi)$ has product character
$\xi_{ve}(k(\xi))=\psi_p(Q^{-1}w\cdot\xi)$ and the central unit
contributes $\omega_p(z)$. These cancel \eqref{eq:52}. On \eqref{eq:50},
$|\det h|_p=Q^N$. Thus the integral is the entire function
\begin{equation}
Z_p(s)=b_p q^{r/2}s_1^{-r} Q^{N(s-1)},\qquad
 Z_p(1/2)\asymp_p q^{-(n^2-1)/2}.
\tag{53}\label{eq:53}
\end{equation}
In particular the even case has exact value $b_p q^{-(n^2-1)/2}$.

Use \S\ref{sec:2} outside $p$ at the finite places. At infinity incorporate
the sign character $\chi_\infty$ of either parity into the first
Whittaker function. By Jacquet's Lemma 2.5 and Theorem 2.7(ii)
in \S\ref{sec:1} there are fixed data for each parity whose finite sum of
integrals equals the archimedean factor. Expand the $K$-finite
tensors into pure tensors and untwist the vectors for use in \eqref{eq:4}.
The combined periods give $Z_p(s)L_\infty(s)L_f(s)$ for the twisted
pair since $L_p=1$. Multiply meromorphically by $1/L_\infty(s)$
before evaluating. This multiplier is entire and bounded at $1/2$
for the two fixed sets of shifts. The periods are holomorphic there
by \eqref{eq:5}. This procedure uses no quotient by a bad finite factor.

\section{Finite Fourier duality and averaging over lines}\label{sec:12}

Let $b=Qy$ and $R_q=\mathfrak o/q\mathfrak o$. In this calculation
$t$ denotes a residue index. The Fourier transform of \eqref{eq:52}
vanishes unless $b\in\mathfrak o^n$ and $b\bmod q\in R_q^\times v^t$.
On this set
\begin{equation}
\widehat\Phi_p(y)=q^{r/2}s_1^{-n}\omega_p(b_1/v_1)
   \sum_{t=0}^{D-1}\chi_p(1+qt)^{-n}
       \psi_p\left(Q^{-1}\frac{v_1(1+qt)b_n}{b_1}\right).
\tag{54}\label{eq:54}
\end{equation}
Indeed the transverse integrations contribute $s_1^{-r}$ and require
$b'\equiv w/z\bmod q$ for $z=x_n$. As $v_1$ is a unit, $b_1$ is a
unit and there is a unique possible class $z\bmod q$, represented
by $z_0=v_1/b_1$. Decompose it as
$z=z_0(1+qt)(1+s_1 u)$ with $0\le t<D$ and $u\in\mathfrak o$.
Each piece has additive measure $s_1^{-1}du$. The two fixed central
characters are trivial on $1+q\mathfrak o$ for large $m$.
By \eqref{eq:49} the character in $u$ is
$\psi_p(q^{-1}(z_0(1+qt)b_n-nc)u)$. Orthogonality first forces
$b_n$ integral and then $z_0 b_n\equiv nc\bmod q$. This condition
is independent of $t$ and gives \eqref{eq:54}. In even depth this reduces
to $q^{-(n+1)/2}\omega_p(b_1/v_1)\psi_p(q^{-2}v_1 b_n/b_1)$ on the
indicated set. At no prime have we divided by $nc$. Both \eqref{eq:52} and
\eqref{eq:54} vanish at zero.

Split \eqref{eq:5} at $1/q$ with $h\in C$ acting on the right. Away from $p$
finite data restrict the rows to a denominator $D_0$ prime to $p$.
Write them as $x/D_0$ directly and $x/(D_0 Q)$ on the dual side,
$x\in\mathbb Z^n$. In the dual integral replace the scalar by $Q$
times a new scalar, giving lower endpoint $q/Q=1/s_1$ and factor
$Q^{n/2}$. Each dual prefactor is thus $q^{r/2}D^{-n/2}$.
Keep each of the at most $p$ terms separate, absorbing their unit
coefficients in the estimates. The other finite weights are bounded
and periodic modulo a fixed $M$ coprime to $p$, uniformly in $Q$
since it is a unit elsewhere. Keep all finite units fixed until the end.

Write $x B_h$ for the local row, where $B_h\in K$ is a unit scalar
times $g_p h$ or $g_p^{-t}h^{-t}$. Here the local row is the argument
of \eqref{eq:52} or the variable $b$ in \eqref{eq:54}. We impose the necessary
generator condition modulo $q$, retaining also the extra direct
condition modulo $s_1$. With $z=x B_h$ the phases are
\begin{equation}
\begin{array}{ll}
 \omega_p(z_n)^{-1}\psi_p(-Q^{-1} w\cdot z'/z_n)
    & z\bmod q\in R_q^\times e,\quad z'\in s_1\mathfrak o^r,\\
 \omega_p(z_1/v_1)\psi_p(Q^{-1}v_1(1+qt) z_n/z_1)
    & z\bmod q\in R_q^\times v^t .
 \end{array}
\tag{55}\label{eq:55}
\end{equation}
A line is a free rank-one direct summand of $R_q^n$. An integral
row $x$ is \emph{primitive at $p$} if $x\notin p\mathbb Z^n$,
equivalently if one coordinate is a $p$-adic unit. Such a row
generates the unique line $R_q(x\bmod q)$. Indeed, if $x\bmod q$
belongs to a line $L$, its multiplier of a generator of $L$ is a
unit precisely when $x$ is primitive at $p$. For example, $\ell e$
generates the last-coordinate line for every prime $\ell\ne p$.

In coefficient coordinates $x$ must generate a line $L_h$. Before
fixed invertible changes of coordinates the two lines are those of
\eqref{eq:37}, now over $R_q$. Normalizing the last or first coordinate
makes the respective charts injective on lines. Each occurring line
therefore has probability $q^{-r}$ for the parameter $h$. This
counts the line even if the sum in \eqref{eq:54} vanishes there.

Use the overlapping partition of \S\ref{sec:7} with $R=R_j$
and $J=G_0$ or $G_0^{-t}$, respectively.
Integration in the real scalar yields a weight $R^{-n/2} F_R(xJ)$
with
\begin{equation}
|F_R(y)|+R\|\nabla F_R(y)\|\ll_{A,p} B_R^{-A},
                    \qquad B_R=\max(1,R/q),
\tag{56}\label{eq:56}
\end{equation}
for every $A>0$. Set $u=\rho R$ in the real scalar integral.
Its lower endpoint $R/q$ or $R/s_1$ is independent of the row.
Differentiating the real test function costs $O(u/R)$, and
differentiating the shell cutoff costs $O(1/R)$. The positive
radial power gives convergence at zero, and the real test functions
and their Fourier transforms have Schwartz decay at infinity.
The imaginary exponent from the real central characters is fixed.
This proves \eqref{eq:56} with arbitrary decay also for $R>q$.

For a line $L$ let $S_L(R)$ be the sum with \eqref{eq:55}, $F_R$ and the
bounded periodic coefficient on the shell for a given $h$ inducing
$L$, using one term at a time. Its corresponding contribution to
the squared $L^2(C)$ norm of the series is bounded by
\begin{equation}
\ll_p R^{-n}\sum_L\sup |S_L(R)|^2.
\tag{57}\label{eq:57}
\end{equation}
The supremum allows all lifts in the indicated fiber and permitted
unit choices. The squared prefactor $q^r$ has canceled the line
probability. Let $N_L^{\mathrm{gen}}(R)$ count integral rows $x$
with $\|xJ\|\le10R$ whose reductions generate $L$. Each row
primitive at $p$ determines exactly one line. For the maximum
alone we may enlarge the count to all nonzero rows reducing into
$L$, including nongenerators. The two ball estimates following
\eqref{eq:13} thus give
\begin{equation}
\sum_L N_L^{\mathrm{gen}}(R)\ll N(R),\qquad
 \max_L N_L^{\mathrm{gen}}(R)\ll N_{1/q}(R).
\tag{58}\label{eq:58}
\end{equation}
Bound the sum of the squares of these counts by their maximum times
their sum. Taking absolute values in \eqref{eq:57} then gives
\eqref{eq:14} times $O_{A,p}(B_R^{-2A})$. Hence we retain only
$R\ge q^{1-a}$, $K_0\le q^a$, now with $a=a_p$. There is no
upper restriction on $R$.

\section{Exceptional lines and polynomial phases}\label{sec:13}

The inverse image $\Gamma_L$ of a line in $\mathbb Z^n$ has index
$q^r$. Choose a shortest nonzero $d_0\in\Gamma_L$ in the $J$-norm,
so $\|d_0J\|\ll q^{1-1/n}$ by Minkowski. Write
$\tau=\min_i\operatorname{ord}_p(d_{0,i})$ with infinite valuation
at zero. Since $p^\tau/K_0\le\|d_0J\|$, we have $\tau<m$ for large
$m$. Discard lines with $\tau\ge\tau_*m$. For fixed $\tau$ there are
$O((K_0q^{1-1/n}/p^\tau)^n)$ possible nonzero rows $d_0/p^\tau$ by
packing, with count zero below the first minimum. The row
$d_0/p^\tau$ is primitive at $p$ and determines the line modulo
$p^{m-\tau}$. Normalizing a unit coordinate leaves $p^{r\tau}$
lifts to lines modulo $q$. The product is $O(K_0^n q^r p^{-\tau})$.
Summing over $\tau\ge\tau_*m$ gives $O(K_0^n q^{r-\tau_*})$
exceptional lines. By \eqref{eq:56}--\eqref{eq:58} and
$N_{1/q}(R)\ll B_R^n q K_0^{b_0}$, their total contribution to \eqref{eq:57} is
\begin{equation}
\ll_{A,p} B_R^{2n-2A}q^{r-\tau_*+2-n(1-a)}K_0^{n+2b_0}
 \le B_R^{2n-2A} O_{A,p}(q^{1-2a}).
\tag{59}\label{eq:59}
\end{equation}

On each remaining line set
\begin{equation}
\beta=\frac12\left(\frac1{n+1}+\frac2{2n+1}\right),\qquad
 b=\lfloor\beta m\rfloor,\qquad s_2=b-\tau.
\tag{60}\label{eq:60}
\end{equation}
Since $\tau_*<1/(n+1)<\beta<2/d<1/n$, we have $s_2\ge1$
for large $m$. Split $\Gamma_L$ into cosets of $\mathbb Z d_0$
and the integer parameter in each coset into progressions of step
$Mp^{s_2}$. The increment $Mp^{s_2}d_0$ vanishes modulo $M$
and modulo $p$. Thus the periodic coefficient and primitivity at
$p$ are constant along the progression, which stays in $\Gamma_L$.
The row itself need not be constant modulo $q$. For a progression
meeting the support write the local row as $z=z_0+j y$ with
$y=Mp^{s_2}d_0 B_h$.
For the two sides put
\[
(\ell(z),U(z),\sigma)=
 \begin{cases}
 (z_n,-w\cdot z',-1)&\text{direct},\\
 (z_1,(1+qt)(v_1z_n-v_nz_1),1)&\text{dual}.
 \end{cases}
\]
Then $\ell(z_0)$ is a unit, $U(z_0)\in q\mathfrak o$ and
$U(y)\in qp^{s_2}\mathfrak o$, since $U$ vanishes on the local
line modulo $q$. On the direct side $y'\in qp^{s_2}\mathfrak o^r$,
so the extra condition modulo $s_1$ is constant too. Moreover
$\operatorname{ord}_p\ell(y)=b$. Indeed the minimum valuation of
$d_0 B_h$ is $\tau<m$, and modulo $q$ it is a multiple of a generator
whose $\ell$ coordinate is a unit. Thus this coordinate has valuation
$\tau$ before multiplication by $Mp^{s_2}$.

The factor $q$ in $U(z_0)$ and $U(y)$ will keep the rational term
from canceling the leading logarithmic coefficient. For large $m$,
$b\ge2$ exceeds both fixed central character conductor exponents.
With $\rho=\ell(y)/\ell(z_0)$ the phase is, up to a constant,
$\psi_p(Q^{-1}P(j))$ for
\begin{equation}
P(j)=\sigma n c_{\log}\log(1+\rho j)
        +\frac{U(z_0)+jU(y)}{\ell(z_0)(1+\rho j)}.
\tag{61}\label{eq:61}
\end{equation}
The removed rational constant on the dual side is $(1+qt)v_n$.
In degree $k\ge1$ the log coefficient is
$\sigma n c_{\log}(-1)^{k+1}\rho^k/k$, of valuation
$kb+\operatorname{ord}_p n-\operatorname{ord}_p k$. The fraction
has coefficient
$(U(z_0)(-\rho)^k+U(y)(-\rho)^{k-1})/\ell(z_0)$ of valuation at
least $m-\tau+kb$.

For every $k\ge d+1$ use $\operatorname{ord}_p k\le k-1$,
since $k\ge p^j\ge 2^j\ge j+1$ for $j=\operatorname{ord}_p k$.
Both coefficients have valuation at least
\[
k(b-1)\ge(d+1)(\beta m-2)=2m+m/d-2(d+1)>2m+1
\]
for $m\ge4d(d+1)$. This controls the whole tail, including powers
of $p$ arbitrarily far out. In degree $d$ put
$e_p=\operatorname{ord}_p n-\operatorname{ord}_p d$.
We have $|e_p|\le d-1<m-\tau$ and
$2-d\beta=1/(2(n+1))=:\zeta_0$. Thus $0\le db+e_p<2m+\iota$
for the same large $m$ and the rational part has strictly higher
valuation. All coefficients are $p$-adically integral, since
$kb-\operatorname{ord}_p k\ge 0$ for $k\ge 1$ and $\ell(z_0)$ is a unit.
The phase is an ordinary real polynomial exponential
in cycles of degree $d$ with leading coefficient of reduced denominator
\begin{equation}
D_d=p^{2m+\iota-db-e_p}\asymp_{n,p}q^{\zeta_0}.
\tag{62}\label{eq:62}
\end{equation}
Indeed reduce each coefficient in $\mathfrak o/Q\mathfrak o$ and
use the primitive additive character there. The sign convention
can reverse a numerator without changing its denominator.

Take $X=\lceil5R/(Mp^{s_2}\|d_0J\|)\rceil$. The step length in
the $J$-norm is $s_{\mathrm{step}}=Mp^{s_2}\|d_0J\|$. Write
$u_0=1/n-\beta=(3n+2)/(2n(n+1)d)$. Since $R\ge q^{1-a}$ and
$s_{\mathrm{step}}\ll q^{\beta+1-1/n}$, we have
$R/s_{\mathrm{step}}\gg q^{u_0-a}\to\infty$. A chord of the ball
of radius $2R$ centered at the origin has length at most $4R$,
so it contains at most $1+4R/s_{\mathrm{step}}\le X$ entries for
large $m$. The bounds needed below are
\begin{equation}
q^{u_0-a}\ll X\ll B_R q^{1+a},\qquad
 u_0-a>\frac1{3n^2},\qquad
 D_d X^{-d}\ll_{n,p}q^{-1/n+da}.
\tag{63}\label{eq:63}
\end{equation}
The upper bound for $X$ uses the first minimum.
For the strict inequality use $u_0>1/(2n^2)$, equivalent
to $n^2-n-1>0$, and $a\le1/(32n^2)$. More precisely, before
relaxing the lower bound on $R$ we have
\[
D_d X^{-d}\ll_{n,p}
 p^{2m+\iota-db-e_p}\left(\frac{p^{b-\tau}q^{1-1/n}}R\right)^d
 \ll_{n,p}p^{-d\tau}q^{-1/n}(q/R)^d .
\]
Thus $b$ cancels even before rounding is estimated. At $R\asymp q$
this is $O_{n,p}(q^{-1/n})$, the scale of the real derivative in
\eqref{eq:43} for a typical direction. For $R\ge q^{1-a}$ the loss $q^{da}$
in \eqref{eq:63} allows for the shorter shells. Equivalently the last
exponent in \eqref{eq:63} is $2-d\beta-d(1/n-\beta-a)$.

\section{Weyl differencing and conclusion at finite depth}\label{sec:14}

For every interval with at most $X$ entries and the polynomial
phase in cycles of \eqref{eq:62} we have
\begin{equation}
\left|\sum_j e^{2\pi i f(j)}\right|
 \ll_{\eta,n} X^{1+\eta}
       \big(D_d^{-1}+X^{-1}+D_d X^{-d}\big)^{1/J_0}
\tag{64}\label{eq:64}
\end{equation}
for all $\eta>0$. Square and group by the difference, then iterate
using Cauchy--Schwarz on the outer differences. After $l$ steps
the outside power of $X$ is $2^l-l-1$, starting at zero and
doubling then adding $l$ at the next step. The inner sums have
$l$ differences on intervals of common support. At $l=d-1=2n$
the phase is linear, so geometric summation bounds the $J_0$-th
power of the original modulus by
\[
\ll_n X^{J_0-d}
 \sum_{|h_1|,\ldots,|h_{d-1}|\le X}
 \min\left(X,\|d!\alpha_d h_1\cdots h_{d-1}\|_{\mathbb R/\mathbb Z}^{-1}\right)
\]
with $\alpha_d$ the leading coefficient. Zero products give
$O_n(X^{d-1})$ inside. For other products use
$d_{d-1}(j)\ll_{\xi,n} j^\xi$ for any $\xi>0$ for the ordered
factorization count. Its value at a prime power $\ell^b$ is
$\binom{b+d-2}{d-2}\le(d-1)^b$, absorbed by $\ell^{\xi b}$ for
large primes, and polynomial in $b$ for the finitely many others.
Group positive products up to $X^{d-1}$ in blocks of length
$D'=D_d/\gcd(d!,D_d)$. Each block costs $O(X+D'\log(2D'))$
before the divisor loss by summing equally spaced residues. Signs
cost a fixed factor. After division by $X^{J_0}$ the estimate is
\[
\ll_{\xi,n} X^{-1}
  +X^{-d+(d-1)\xi}(1+X^{d-1}/D')(X+D'\log(2D')) .
\]
For $D_d\le X^d$ expand, use $D_d/d!\le D'\le D_d$ and take
$\xi$ sufficiently small to absorb the divisor and logarithmic
losses into $X^{J_0\eta}$. Otherwise \eqref{eq:64} is trivial.

By \eqref{eq:62}--\eqref{eq:63} the parentheses in \eqref{eq:64} are
$O_{n,p}(q^{-1/(3n^2)})$ since $\zeta_0\ge1/(3n^2)$ and
$1/n-da\ge1/(3n^2)$. With $\eta=a=a_p$ the relative saving in $q$
is at least
\[
1/(3n^2J_0)-(1+a)a>8a .
\]
Partial summation with \eqref{eq:56} gives
$O_{A,p}(B_R^{-A}Xq^{-8a})$ per progression, increasing the
initial decay order to absorb $B_R^\eta$. From a point in the
support we may travel a distance $8R$ in either direction along
the progression and remain in the ball of radius $10R$ centered
at the origin. This gives $\gg X$ entries by the step length.
They remain primitive at $p$ and hence generate $L$, even outside
the support. Distinct progressions give disjoint sets of entries.
Consequently on each good line
\begin{equation}
|S_L(R)|\ll_{A,p} B_R^{-A} q^{-8a} N_L^{\mathrm{gen}}(R).
\tag{65}\label{eq:65}
\end{equation}
Using only generators is essential to \eqref{eq:58}. The argument bounds
the supremum in \eqref{eq:57} even if the phase changes within a fiber.

By \eqref{eq:14}, \eqref{eq:57}--\eqref{eq:59} and \eqref{eq:65}, each squared shell is
$\ll_p B_R^{-4} q^{1-a/2}\mathcal H$, taking $A$ large.
Sum the shell norms in $L^2(C)$ over the two interlaced dyadic
families of \S\ref{sec:7}. Since $R\gg K_0^{-1}$ on occupied
shells, there are $O(1+\log q+\log\mathcal H)$ such scales below
$q$. Above $q$ the factor $B_R^{-2}$ in the norm decreases by
a factor of two at each step. Integrating over the finite units
last by the triangle inequality gives
\begin{equation}
\int_C |E_\Phi(gh,1/2)|^2\,dh
 \ll_p q^{1-a/2}\mathcal H(1+\log q+\log\mathcal H)^2 .
\tag{66}\label{eq:66}
\end{equation}
Apply Cauchy--Schwarz to \eqref{eq:4} and insert the normalized $C$ average
in the second squared integral. The first vector has bounded norm
by \eqref{eq:8} and the fixed away data. Use \eqref{eq:51}, \eqref{eq:66} and \eqref{eq:12} for the
$K_n(Q)$-fixed second vector to get
\[
|P_\Phi(1/2)|\ll_{\epsilon,p}
          q^{(1-a/2)/2+N\epsilon}(1+\log q).
\]
Take $\epsilon=a/(32N)$ and allow $q^{a/32}$ for the logarithm.
By \eqref{eq:53} and the fixed local combinations the total exponent of
$q$ is at most $n^2/2-3a/16<n^2/2-2\delta_{n,p}$.
As $Q=Dq^2$ with $D=1$ or $p$, this proves \eqref{eq:2} for large depth.
For the finitely many smaller conductors apply regularity in \S\ref{sec:6} at
$t=0$ to the fixed twisted pairs and enlarge the constant.
\qed

Appendix~\ref{app:scope} gives examples illustrating the two
estimates and specifies the scope of the algebraic checks.

\appendix
\section{Scope of the equal-rank argument and limits of the estimates}\label{app:scope}

\subsection{What is covered}

The argument concerns two \emph{fixed} unitary cuspidal representations
of $\mathrm{GL}_n(\mathbb A_{\mathbb Q})$, $n\ge2$. Its savings over
the exponent $n^2/4$ are
\[
\delta_n=(512 n 4^n)^{-1},\qquad \delta_{n,p}=(512 n^2 4^n)^{-1}.
\]
The latter applies to every power of \emph{one fixed prime}, including
odd powers, with a constant depending on $p$ and the pair. It includes
the dyadic and ramified cases. Small conductors are covered by
regularity for a finite list of fixed pairs. The estimates concern
the finite function, equivalently the completion multiplied
meromorphically by the entire reciprocal of the gamma product after
removing any conductor power.

In both estimates the saving in the exponent of $q$ is $3a/16$
after the height and logarithmic losses. Since $|t|=q^2$ or
$Q=Dq^2$ with $D$ bounded for fixed $p$, this gives $3a/32$
in the original variable, or $3/2$ times the stated $a/16$.

There are two different local mechanisms. At infinity only the
recombined local integral is positive. The separated terms have
uniform derivative bounds and the second cusp form has a weighted
integrated supremum estimate along the centralizer. At a finite
place the second vector is an exact eigenvector for the compact
centralizer. In even depth the relevant congruence character space
has dimension one. In odd depth its dimension is $p^{n(n-1)/2}$.
A nondegenerate commutator pairing on matrices with last row zero
and the support bound give this dimension from opposite directions.
One chooses a centralizer eigenvector in that space, then matches
the first restriction to its conjugate. The transform also has
$p$ terms instead of one. The finite losses are harmless for fixed $p$.

The local compatibility for pairs used in the proof concerns factors
and conductors at a single place. The global announcements discussed
in \S\ref{sec:1} play no role in the estimates. We make no claim of
historical priority or optimality of the exponents.

\subsection{A sharp absolute count even on the identity lattice}

Write $r=n-1$, $q^2=|t|$ and use the direct real test \eqref{eq:23} with
standard lattice indicators at finite places. Take the absolute
value inside the row sum and the scalar and finite-unit integrals.
Keep only the rows
\[
\mathcal B_q=\{x\in\mathbb Z^n:q/2\le x_n\le3q/5,\quad
                 |x_i|\le q/(100n)\ \ (i<n)\}.
\]
These lie on one shell of size comparable to $q$. For
$h=I+\sum_{j=1}^r u_j\theta^j$, $|u_j|\le1$, their contribution is
\[
B(u)=q^{r/2}\sum_{x\in\mathcal B_q}
       f_0(q(xh)'/x_n)\int_{1/q}^\infty a_0(zx_n) z^{n/2}\,d^\times z .
\]
Here $(xh)_n=x_n$. The radial integral equals
$x_n^{-n/2}\int a_0(s)s^{n/2}\,d^\times s\asymp q^{-n/2}$.
The free coordinates $(xh)_{n-j}/x_n$ in increasing $j$ equal
\[
u_j+\frac{x_{n-j}}{x_n}+
        \sum_{i=1}^{j-1}u_i\frac{x_{n-j+i}}{x_n}.
\]
The map is triangular with determinant one. Solving successively
for output in $(-1/q,1/q)^r$ gives $|u_j|\le 1/q+j/(50n)<1$
for large $q$, by induction. Thus the integral of the angular weight
over the box is exactly $q^{-r}\int f_0$. There are
$\asymp_n q^n$ rows, whence
\[
\int B(u)\,du\asymp q^{1/2},\qquad
       \int B(u)^2\,du\gg q .
\]
Conversely the box bound \eqref{eq:13} gives $O(q)$ rows at any $u$, each
of cost $O(q^{-1/2})$. This gives the matching upper bound.

The even finite-depth example uses \eqref{eq:52}, lattice tests elsewhere
and a real Gaussian. Keep $\mathcal B_q$ with $p\nmid x_n$, retaining
$\asymp_{n,p}q^n$ rows. The real radial integral is $\asymp q^{-n/2}$
by scaling. Each such row is primitive at $p$ and generates a line
in the last-coordinate chart met with probability $q^{-r}$ by
\eqref{eq:37}. The same first and second moment conclusions follow,
using \eqref{eq:58} for the upper bound.
In both examples an absolute estimate alone gives the full cost
$q^{(n^2-1)/2}q^{1/2}=q^{n^2/2}$. The lower bounds are for these
positive majorants. They make no lower-bound assertion for a period
or an $L$-value.

\subsection{Why the derivative order matters}

Again use the identity lattice on the direct real side with a fixed
large box constant $C$ in \eqref{eq:40}. For a positive-measure set of $h$,
of measure bounded below independently of $q$, \emph{all} nonzero
directions in that box have longitudinal coordinate
$|z_n|\ge c_0 q^{1-1/n}$ for some fixed $c_0>0$.
Indeed if a shorter one exists its lattice length is
$O_C(c_0q^{1-1/n}+q^{-1/n})$. At dyadic length $D\gg1$ use the
$O(D^n)$ possible rows and the angular measure
$O_C(q^{-r/n}D^{-r})$ from \eqref{eq:36}. Summing gives
$O_C(c_0+q^{-r/n})$, smaller than half the box measure on choosing
$c_0$ sufficiently small. Minkowski still supplies a direction.

On these directions at $R\asymp q$ the logarithmic derivative scale
$T(|z_n|/R)^{2n}$ is comparable to one. The ratio contribution is
smaller by the calculation of \eqref{eq:43}. After $2n-2$ positive integral
shifts the second derivative scale stays bounded below. The relative
upper bound containing its square root gives no power gain. Increasing
the order by one changes the initial scale to $q^{-1/n}$, while
$X^{-1}\lambda_{2n+1}^{-1/2}$ still has size $q^{-1/(2n)}$ at these
typical lengths. This limitation concerns the particular derivative
test. Other ways of exploiting phase information remain possible.

\subsection{Aspects left open by this method}

\paragraph{Varying prime, conductor $p^2$.} Here $m=1$ and \eqref{eq:60} gives
  $b=0$. Even when the shortest direction is primitive at $p$, the
  progression step no longer makes the unit coordinate constant
  modulo $p$. The logarithmic expansion \eqref{eq:61} is unavailable on the
  whole progression. Forcing a factor of $p$ into the step can exceed
  the typical unrefined length $p^{1/n}$. The minimum-depth threshold,
  the bounded number of extra terms at odd depth and constants from
  floors in \eqref{eq:62} would also have to be tracked in any uniform theorem.
  A different estimate for short sums of characters with rational
  phases would be needed for this reduction.

\paragraph{Unequal ranks.} The common quotient in \eqref{eq:4} and the two opposite
  Whittaker expansions of equal size are what give one row, one
  centralizer and the exact local exponent. The usual unequal-rank
  integral restricts a larger Whittaker function to a smaller group
  and may include additional unipotent integration. It does not give
  this same two-cusp-form mirabolic Eisenstein period. The equality
  of the two restriction spaces and the accounting in \eqref{eq:24} and \eqref{eq:53}
  would need replacements. This is a limitation of the argument
  even where other methods give unequal-rank estimates.

\paragraph{Number fields.} A fractional ideal lattice, multiple ideal
  classes, the unit lattice in the scalar quotient, and real or
  complex factors of different sizes enter the row counts. In
  particular a direction short in the product of archimedean spaces
  need not have the required longitudinal size at a given oscillating
  place. One would have to control the other places, the unit sums
  and the exceptional directions together. No such uniform estimate
  is asserted here.

\paragraph{Hybrid parameters and varying representations.} The height
  argument uses fixed away data and the constants in the differential
  estimates involve the infinitesimal characters. The treatment of
  the finite twist uses only two fixed real parities. Neither
  argument gives a joint hybrid saving as stated.

\subsection{Exact algebraic checks}

The companion program uses integer coefficients and exact fractions.
The finite calculations below illustrate the constructions at the
indicated ranks and moduli. The last row also describes the
polynomial inequalities proved for all ranks.

\begingroup
\small
\setlength{\LTpre}{0.75\baselineskip}
\setlength{\LTpost}{0.6\baselineskip}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.235\linewidth}@{\hspace{1.4em}}p{\dimexpr.765\linewidth-1.4em\relax}@{}}
\toprule
\textbf{Calculation} & \textbf{Range and content}\\
\midrule
\endhead
\bottomrule
\endfoot
Enveloping algebra &
$2\le n\le5$. Both signs, independent central scalars, commutators with every generator, all pivots, the quadratic correction, side of substitution, linear symbols, modulation and completed commuting power traces.\\
\addlinespace[0.45\baselineskip]
Integral polynomial geometry &
$2\le n\le6$. Characteristic polynomial, nilpotent columns and cyclic rows, inverse and both chart determinants, unimodularity of the alternating form used in odd depth.\\
\addlinespace[0.45\baselineskip]
Support at zero Iwasawa valuations &
All invertible leading blocks over $\mathbb Z/q$ for $(n,q)=(2,4),\allowbreak(2,9),\allowbreak(3,4),\allowbreak(3,9),\allowbreak(4,3),\allowbreak(5,2)$. Compares the lower-entry tests in \eqref{eq:50} with upper unipotence.\\
\addlinespace[0.45\baselineskip]
Local Fourier sums &
$2\le n\le5$. Both parities at $p=2,3,5$, including $p\mid n$. Direct finite sums with a nontrivial extra unit character are compared to \eqref{eq:54} modulo the cyclotomic polynomial. Every frequency is used for $n=2$, $Q\le32$ among the test configurations. Other tests use specified frequencies on and off the support.\\
\addlinespace[0.45\baselineskip]
Logarithm and rational part &
$2\le n\le8$, $p=2,3,5,7,11,13$. Deterministic large depths, both signs and parities, exact valuations and denominator, and comparison with a longer logarithm and the unexpanded rational function.\\
\addlinespace[0.45\baselineskip]
Exponents &
$2\le n\le32$. All pairs of wedge indices, every differencing step, one period of floors per rank, derivative identities, local and global exponents. Further polynomial certificates check the rank induction and inequalities for arbitrary excess depth and tail degree.\\
\end{longtable}
\endgroup

For the latter certificates write $n=2+x$, $J_0=4n^2+y$ with
$x,y\ge0$. The base $4^2=16$ and the checked implication
$J_0\ge4n^2\Rightarrow4J_0\ge4(n+1)^2$ justify this substitution.
The other variables are $m-4d(d+1)$ and $k-(d+1)$ in the tail proof.
After clearing positive denominators the program checks identities
by zero coefficients and lower bounds by nonnegative coefficients,
requiring a positive constant term for strict inequalities. This
certifies the stated scalar budgets without extrapolating a table.

The calculations in the enveloping algebra illustrate the induction
of \S\ref{sec:5} in small ranks. The general induction, global unfolding,
smooth restriction and norm, analytic continuation, uniform Fourier
bounds, lattice estimates and cancellation arguments are proved in
the text.

\section*{Author contributions and acknowledgments}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{0.45\baselineskip}

\bibitem{Blomer}
V.~Blomer.
\href{https://doi.org/10.1007/s00039-012-0166-7}{\emph{Period integrals and
Rankin--Selberg $L$-functions on $\mathrm{GL}(n)$}}.
Geom. Funct. Anal. \textbf{22} (2012), no.~3, 608--620.
\href{https://arxiv.org/abs/1106.2296v2}{arXiv:1106.2296v2}.

\bibitem{gln}
\texttt{constantterm/gln}.
\href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Main.lean}{\texttt{Results/\allowbreak Main.lean}}.
GitHub, commit \texttt{9924a353}, December 29, 2026.

\bibitem{DJN}
J.~Dobrowolski, S.~Jana and R.~Nunes.
\emph{Regularized spectral expansion of a Rankin--Selberg period and moments}.
Preprint, 2026.
\href{https://arxiv.org/abs/2609.01358v2}{arXiv:2609.01358v2}.

\bibitem{Flath}
D.~Flath.
\href{https://doi.org/10.1090/pspum/033.1/546596}{\emph{Decomposition of representations into tensor products}}.
Proc. Sympos. Pure Math. \textbf{33}, part~1 (1979), 179--183.

\bibitem{HT}
M.~Harris and R.~Taylor.
\href{https://doi.org/10.1515/9781400837205}{\emph{The Geometry and
Cohomology of Some Simple Shimura Varieties}}.
With an appendix by V.~G.~Berkovich. Annals of Mathematics Studies
\textbf{151}, Princeton University Press, Princeton, NJ, 2001.

\bibitem{Henniart}
G.~Henniart.
\href{https://doi.org/10.1007/s002220050012}{\emph{Une preuve simple des conjectures de Langlands pour $\mathrm{GL}(n)$ sur un corps $p$-adique}}.
Invent. Math. \textbf{139} (2000), no.~2, 439--455.

\bibitem{HN}
Y.~Hu and P.~D.~Nelson.
\emph{The subconvexity bound for standard $L$-function in level aspect}.
Preprint, 2025.
\href{https://arxiv.org/abs/2503.12310v1}{arXiv:2503.12310v1}.

\bibitem{HY}
P.~Humphries and L.~Yang.
\emph{Rankin--Selberg subconvexity via spectral reciprocity}.
Preprint, 2026.
\href{https://arxiv.org/abs/2606.11451v1}{arXiv:2606.11451v1}.

\bibitem{Jacquet}
H.~Jacquet.
\href{https://doi.org/10.1090/conm/489/09547}{\emph{Archimedean Rankin--Selberg integrals}}.
Contemp. Math. \textbf{489} (2009), 57--172.

\bibitem{JPSS}
H.~Jacquet, I.~I.~Piatetskii-Shapiro and J.~A.~Shalika.
\href{https://doi.org/10.2307/2374264}{\emph{Rankin--Selberg convolutions}}.
Amer. J. Math. \textbf{105} (1983), no.~2, 367--464.

\bibitem{JS}
H.~Jacquet and J.~A.~Shalika.
\href{https://doi.org/10.2307/2374103}{\emph{On Euler products and the classification of automorphic representations~I}}.
Amer. J. Math. \textbf{103} (1981), no.~3, 499--558.

\bibitem{Jana}
S.~Jana.
\href{https://doi.org/10.1017/fms.2022.39}{\emph{The second moment of
$\mathrm{GL}(n)\times\mathrm{GL}(n)$ Rankin--Selberg $L$-functions}}.
Forum Math. Sigma \textbf{10} (2022), Paper No.~e47, 39~pp.
Theorem~2.1 is Theorem~2 in
\href{https://arxiv.org/abs/2012.07817v2}{arXiv:2012.07817v2}.

\bibitem{MV}
P.~Michel and A.~Venkatesh.
\href{https://doi.org/10.1007/s10240-010-0025-8}{\emph{The subconvexity problem for $\mathrm{GL}_2$}}.
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{111} (2010), 171--271.

\bibitem{MS}
S.~D.~Miller and W.~Schmid.
\href{https://doi.org/10.1016/j.aim.2012.06.001}{\emph{On the rapid decay of cuspidal automorphic forms}}.
Adv. Math. \textbf{231} (2012), no.~2, 940--964.
\href{https://arxiv.org/abs/1106.2149v1}{arXiv:1106.2149v1}.

\bibitem{Nelson}
P.~D.~Nelson.
\emph{Bounds for standard $L$-functions}.
Preprint, 2021, revised 2026.
\href{https://arxiv.org/abs/2109.15230v3}{arXiv:2109.15230v3}.

\bibitem{VII}
OpenAI.
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/VII/paper.pdf}{\emph{The grand Riemann hypothesis and the generalized Ramanujan conjecture}}.
The arithmetic tensor curve, Paper~VII, December 30, 2026.

\bibitem{VIII}
OpenAI.
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/VIII/paper.pdf}{\emph{Langlands reciprocity and functoriality for general linear groups over number fields}}.
The arithmetic tensor curve, Paper~VIII, December 30, 2026.

\bibitem{PW}
Q.~Peng and P.~Wu.
\emph{Direct Analytic Subconvexity for $\mathrm{GL}_3\times\mathrm{GL}_3$
Rankin--Selberg $L$-Functions}.
Preprint, Zenodo, January 1, 2027.
\href{https://doi.org/10.5281/zenodo.25878161}{doi:10.5281/zenodo.25878161}.

\bibitem{Pham}
Minh Khoa Pham.
\href{https://github.com/robertkohahimn/effective-que-random-wave/blob/0406a2de8debe493bd8ed428ff098217e23061d1/main.tex}{\emph{Optimal power-saving effective Maass and holomorphic QUE on
$\mathbb H^2$, $S^*\mathbb H^2$, and $\mathbb H^3$, Planck-scale
shrinking-ball and restricted geodesic QUE, Sarnak--Watson $L^4$
bounds and the random wave asymptotic, and universal Maass
$\mathrm{GL}_n(\mathbb A_F)$ Lindel\"of}}.
Theorem~1.1(b) in
\texttt{robertkohahimn/\allowbreak effective-\allowbreak que-\allowbreak random-\allowbreak wave},
commit \texttt{0406a2de}, January 1, 2027.
For the earlier companion with regular algebraic hypotheses see
\href{https://hexagonmath.org/2612.09328v2}{\texttt{hexagon:2612.09328v2}}.

\bibitem{Serre}
J.-P.~Serre.
\href{https://doi.org/10.1007/978-1-4757-5673-9}{\emph{Local Fields}}.
Translated by M.~J.~Greenberg.
Graduate Texts in Mathematics \textbf{67}, Springer-Verlag, New York, 1979.

\bibitem{Shalika}
J.~A.~Shalika.
\href{https://doi.org/10.2307/1971071}{\emph{The multiplicity one theorem for $\mathrm{GL}_n$}}.
Ann. of Math. (2) \textbf{100} (1974), no.~2, 171--193.

\bibitem{Shintani}
T.~Shintani.
\href{https://doi.org/10.3792/pja/1195518347}{\emph{On an explicit formula for class-1 ``Whittaker functions'' on $\mathrm{GL}_n$ over $\mathfrak P$-adic fields}}.
Proc. Japan Acad. \textbf{52} (1976), no.~4, 180--182.

\bibitem{ST}
K.~Soundararajan and J.~Thorner, with an appendix by F.~Brumley.
\href{https://doi.org/10.1215/00127094-2018-0065}{\emph{Weak subconvexity without a Ramanujan hypothesis}}.
Duke Math. J. \textbf{168} (2019), no.~7, 1231--1268.
\href{https://arxiv.org/abs/1804.03654v2}{arXiv:1804.03654v2}.

\bibitem{Sun}
Q.~Sun.
\emph{Bounds for $\mathrm{GL}_2\times\mathrm{GL}_2$ $L$-functions in depth aspect}.
Preprint, 2020.
\href{https://arxiv.org/abs/2012.10835v1}{arXiv:2012.10835v1}.

\bibitem{Yang}
L.~Yang.
\emph{Relative trace formula, subconvexity and quantitative nonvanishing of
Rankin--Selberg $L$-functions for $\mathrm{GL}(n+1)\times\mathrm{GL}(n)$}.
Preprint, 2023, revised 2026.
\href{https://arxiv.org/abs/2309.07534v2}{arXiv:2309.07534v2}.

\end{thebibliography}
\end{document}